\documentclass[12pt,letterpaper]{article}
\usepackage[margin=1.02in,headheight=16pt,headsep=14pt,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,booktabs,tabularx,array,longtable,graphicx,microtype,xcolor,fancyhdr,enumitem,hyperref,bookmark}
\definecolor{ink}{HTML}{183831}\definecolor{accent}{HTML}{095D58}\definecolor{mute}{HTML}{455E55}
\hypersetup{colorlinks=true,urlcolor=accent,linkcolor=accent,pdftitle={Exact dyadic densities for a ramified Gram fiber},pdfauthor={Justin Candler}}
\setlist{itemsep=2pt,topsep=4pt}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\newcommand{\code}[1]{\texttt{\detokenize{#1}}}

\begin{document}

\pagenumbering{roman}\thispagestyle{empty}
\begin{center}\vspace*{.4in}{\sffamily\small\bfseries\color{accent}NOUS INDEPENDENT RESEARCH}\par\vspace{.46in}
{\fontsize{30}{35}\selectfont\bfseries\color{ink}Exact dyadic densities\par for a ramified Gram fiber}\par\vspace{.23in}
\begin{minipage}{.87\linewidth}\centering\Large Two density classes for six squares over $\mathbb Q_2(\sqrt2)$\end{minipage}
\par\vspace{.35in}\resizebox{!}{1.12in}{\includegraphics{nous.png}}
\par\vspace{.45in}{\large Justin Candler}\par With Uriel, AI research assistant\par Version 1.1 $\cdot$ 28 November 2026\end{center}\vfill
\begin{center}\sffamily Local calculations in the Lean formalization of RH\\by Levent Alp\"oge with Claude\par\small \href{https://github.com/leanprover-community/riemann-hypothesis/tree/40e56bab026552e089d7afcfeff08d2defb9c005}{Original Lean tree, revision \code{40e56bab}}\end{center}
\clearpage\section*{Abstract}

For the six-square form over the integers of $K=\mathbb Q_2(\sqrt2)$, we determine the exact density of every target of valuation $4k$, for $k\ge1$. Writing the target as $4^k(a+b\pi)$ with $\pi^2=2$ and $a$ odd, the density is $2+2/256^k$ if $b$ is even and $2-2/256^k$ if $b$ is odd. Both values are realized. The class is first resolved at uniformizer depth $4k+2$, and the tube density is constant from that depth onward. At the preceding depth the two classes share one ball of density two.

A primitive-vector permutation and an exact descent for the all-divisible vectors give the counts at every resolving depth. The descent divides densities by sixteen for each factor of two removed from the target. The two signs arise from distinct low-precision obstructions and persist under this same contraction. Identification of the base completion, the integral coordinate lattice and the scalar Haar normalization transports the density to the original rank-one regular Gram-fiber measure for the three-variable identity Hermitian form over $\mathbb Q(\sqrt2,i)/\mathbb Q(\sqrt2)$. The equality holds for every admissible family with scalar integers of mass one.

The Lean validation covers the finite counts, cutoff and original-measure endpoint. Independent finite convolutions supply exact controls. The proof uses finite lifting and the pinned pointwise regularity theorem for its universal and measure-theoretic claims.
\clearpage
\makeatletter
\begingroup\small\setlength{\parskip}{0pt}
\renewcommand*{\l@section}[2]{\addvspace{3pt}\@dottedtocline{1}{0em}{1.9em}{#1}{#2}}
\tableofcontents\endgroup
\makeatother
\clearpage\pagenumbering{arabic}
\section{Main theorem and scope}
\label{sec:unit-classification}
This study uses the original Lean formalization of the Riemann hypothesis and Dirichlet GRH by Levent Alp\"oge with Claude~\cite{alpoge2026}. We use the original source tree at revision \code{40e56bab}, as preserved in the \href{https://github.com/leanprover-community/riemann-hypothesis/tree/40e56bab026552e089d7afcfeff08d2defb9c005}{Lean community repository}. The local calculation here concerns its rank-one regular Gram-fiber interface.
For each positive integer $k$, there are exactly two original regular Gram-fiber masses on the shell of valuation $4k$. Both occur for every admissible fiber family. The rule uses one coefficient of the residual unit. Write $s=4^k u$, where $u=a+b\pi\in\mathcal O^\times$ and $\pi^2=2$. With $L$ the original Gaussian coordinate lattice, the theorem is
\[
m_{[s]}(L)=
\begin{cases}
2+2/256^k,& b\equiv 0\pmod2,\\
2-2/256^k,& b\equiv 1\pmod2.
\end{cases}
\]
The possible values are attained at $u=1$ and $u=1+\pi$. The first permanent tube-ratio cutoff is $4k+2$ uniformizer digits for every unit. At depth $4k+1$, the shell is represented by a single target ball and its ratio is $2$.

Here $F=\mathbb Q(\sqrt2)$, $K=F_v$ at its unique dyadic place, and the original form is the rank-three identity Hermitian form over $F(i)/F$. The measure convention is scalar additive Haar mass one on the integers. The neutral reference value two lies strictly between the two masses for any finite $k$. This result computes the image of the original pointwise mass function on a specified shell. It says which value occurs at each point and proves that each value occurs within a single measure family.

\subsection{The residue partition and its difference from a square class}
The completed integers identify with $\mathbb Z_2[\pi]$. An element $a+b\pi$ is a unit exactly when $a$ is odd. In the quotient by the rational element $2$, the image of $\pi$ is nilpotent and the residue ring is $\mathbb F_2[\bar\pi]/(\bar\pi^2)$, with two units, $1$ and $1+\bar\pi$. Thus every integral unit has a unique residual choice $\epsilon\in\{0,1\}$ and some $w\in\mathcal O$ such that
\[
u=1+\epsilon\pi+2w.
\]
Only the residual choice is needed. In Lean, applying the coefficient digit map to the given unit and its inverse yields a product equal to one. The real coefficient of this product reduces to a product in $\mathbb F_2$, forcing both real coefficients to equal one. The imaginary coefficient determines $\epsilon$. The kernel of the first rational digit is the ideal generated by $2$. The previously verified equality between the depth-two uniformizer cell and the first coefficient cylinder supplies the actual witness $w$ in the completed order.

The square map on the two-element unit group of this quotient sends both elements to one. It follows that every integral unit square occurs in the positive residue class. A positive-class unit need not be a square in the completed order. For example $u=1+2\pi$ belongs to the positive class. Modulo $4$, the square of a unit $c+d\pi$ with odd $c$ has coefficient pair $(1,0)$ if $d$ is even, and $(3,2)$ if $d$ is odd. The pair $(1,2)$ of $1+2\pi$ is absent. The earlier Lean declaration \code{RamDilate.Near.twist_nonsquare} checks that obstruction. The present result assigns $4(1+2\pi)$ the same original mass $257/128$ as $4$, using the congruence class of its unit and the same normalized lattice measure. This example tests the substantive distinction between a square orbit and the domain of a density formula.

\subsection{What is being measured}
Put $F=\mathbb Q(\sqrt2)$ and $E=F(i)$. Let $v$ be the unique place of $F$ over two and use the basis $(1,i)$ for the $E/F$ coordinates. The original Hermitian datum has $J=I_3$. Its single Gram coordinate $[s]$ is the $1\times1$ Hermitian matrix with scalar $s$. We write $m_{[s]}(L)$ for the fiber family's mass of the original integral coordinate lattice. In the local model, put
\[
 Q(x)=\sum_{j=1}^6 x_j^2,\qquad
 \rho_d(s)=\frac{\#\{\bar x\in(\mathcal O/\pi^d)^6: Q(\bar x)=\bar s\}}{2^{5d}}.
\]
The tube ratio $\rho_d(s)$ divides the ambient mass of $\{x\in\mathcal O^6:Q(x)\in s+\pi^d\mathcal O\}$ by the scalar mass of $s+\pi^d\mathcal O$. A pointwise fiber mass comes from the original regularity theorem at a fixed nonzero $s$. The experiment supplies exact counts at specified depths, and the proof supplies equality on a cofinal sequence for the very same $s$.

\subsection{Tests that distinguish three claims}
The first check asks whether a sign persists under finer precision. Depth $4k+1$ produces an exact count of two, which disagrees with the stable value in either branch. The second asks whether the split follows unit square classes. The even-coefficient nonsquare $1+2\pi$ gives a direct counterexample to that interpretation. The third asks which normalization the equation uses. Replacing the original half-trace coordinate by the full trace keeps the solution locus after rescaling the target but changes the density through the target Haar volume. These tests cover the finite count, the residue classification and the original-measure bridge.

The earlier $3/4$ and $63/64$ results specialize the Gaussian datum at the dyadic place of $\mathbb Q$. The theorem here is at the different base completion $\mathbb Q_2(\sqrt2)$, with residue-field size two, ramification index two, and a different primitive density. At target four, the density is $257/128$ in this field. The classification uses congruence classes of the target unit modulo $2\mathcal O$.
\section{The base completion, lattice and Haar measures}
It is easy to mistake the two successive systems of coordinates. An element of the base completion is $a+b\pi$ with $a,b\in\mathbb Q_2$. An element in a Hermitian coordinate is $x+yi$ with $x,y\in K$. The first pair describes ramification of $2$; the second describes conjugation. An integral source vector has three entries over the tensor algebra, six entries over $K$, or twelve ordinary $2$-adic scalar coordinates. The counting dimension is six over $K$. Counting twelve independent variables over $\mathbb Z_2$ is also possible, provided one imposes both coordinate equations of a $K$-valued target.
\par
The Lean model of $K$ is the quadratic algebra with generator satisfying $\pi^2=2$. What licenses the field structure? A square root of two in $\mathbb Q_2$ would have $2v_2(x)=v_2(2)=1$, an impossibility for integer-valued $v_2$. The implementation takes the valuation of the putative equality and uses the valuation-of-a-power lemma. The field receives its spectral norm over $\mathbb Q_2$. Finite dimensionality gives local compactness. The ultrametric inequality, characteristic zero and properness provide the input required by the original local-ring predicate. The field in this step is complete.
\subsection{Why coordinate integrality gives the whole unit ball}
Normalize the absolute value by $|2|=1/2$. Then $|\pi|^2=1/2$. For nonzero coefficients $a,b$, the two numbers $|a|$ and $|b||\pi|$ cannot coincide. Squaring an equality would give $2v_2(a)=1+2v_2(b)$. The strong triangle inequality therefore gives the exact formula
\[
       |a+b\pi|=\max\{|a|,|b||\pi|\}.
\]
The zero-coefficient cases follow directly. If the maximum is at most one then $|a|\leq1$ and $|b|\leq\sqrt2$. The possible nonzero values of $|b|$ are integer powers of two, so the second inequality forces $|b|\leq1$. The converse follows from the same identity. This proves $\mathcal O=\mathbb Z_2+\mathbb Z_2\pi$ as a statement about the topology installed on the actual field. Merely defining a set by integral coefficients would leave open why it is the valuation ring used to fix Haar volume.
\par
Examples distinguish this norm from the rational norm of a coefficient. The element $\pi/2$ has $b=1/2$ and norm $\sqrt2$, hence lies outside the integers. The element $1+\pi$ has norm one, hence is a unit. Nevertheless its coefficient of $\pi$ is odd, and it cannot be a sum of any number of integral squares. Norm and representability are different properties. This unit is a sensitive test for any unwarranted conclusion that a primitive quadratic form represents all units with the same density.
\subsection{Two useful depth conventions}
The quotient by $\pi^r$ has $2^r$ elements. When $r=2j$ it has basis coordinates modulo $2^j$ and $2^j$. When $r=2j+1$ the coordinates are taken modulo $2^{j+1}$ and $2^j$. This follows by multiplying the basis $(1,\pi)$ by $\pi^r$. At odd depth the two moduli are different. Applying the same modulus to both at depth five would double the number of target cells and invalidate the normalization.
\[
\begin{array}{c|c|c|c}
 r&\pi^r\mathcal O& \text{coordinate moduli}& |\mathcal O/\pi^r|\\\hline
 3&2\pi\mathcal O&(4,2)&8\\
 4&4\mathcal O&(4,4)&16\\
 5&4\pi\mathcal O&(8,4)&32\\
 6&8\mathcal O&(8,8)&64\\
 9&16\pi\mathcal O&(32,16)&512\\
 10&32\mathcal O&(32,32)&1024
\end{array}
\]
The initial target-four bridge used the cofinal subsystem $2^{j+5}\mathcal O$ for $j\ge0$. Its first cell lies at uniformizer depth ten. Every neighborhood of four contains one of these cells. The proof needs no assertion that ten is the first depth at which the total count has its final value. Indeed the direct counts show that value already at depth six.
\subsection{From the CM datum to six squares}
Take a vector with entries $z_j=x_j+iy_j$. The diagonal Hermitian pairing gives $\sum_j\overline z_jz_j=\sum_j(x_j^2+y_j^2)$, an element of the scalar field. The algebra trace of a scalar in a two-dimensional algebra counts it twice. The original scalar target map is one half of that trace. These two factors cancel, leaving precisely $Q$. One has to prove both facts in the tensor algebra. Computing the norm in an informal symbol $i$ would miss which source and target Haar measures the definition installed.
\par
The proof starts over $F$, before base change. The totally real property of $F$ matters because the original statement assumes a CM extension. Every complex embedding sends $\sqrt2$ to a root of $X^2-2$, both real. Its image fixes every $a+b\sqrt2$ under complex conjugation. The real embedding also proves $-1$ is a nonsquare in $F$. A real embedding of $E$ would send $i$ to a real square root of $-1$, which is impossible. Every complex embedding sends $i$ to $i$ or $-i$ and respects the displayed conjugation on $E$. The formal datum satisfies the original four requirements: total reality, total complexity, degree two and compatibility at every embedding.
\par
In the basis $1,i$ of one Hermitian entry the trace pairing has matrix $\mathrm{diag}(2,2)$. The cross terms have trace zero because conjugation sends $i$ to $-i$ and preserves the trace. The bottom-right term uses $\overline i\,i=1$. Across different entries the identity matrix supplies zeros. Consequently the original trace Gram matrix is $2I_6$. It is a theorem about the actual global matrix, subsequently mapped into the local scalar field. The construction works even if one does not choose a canonical isomorphism between coordinates in different presentations of the tensor product.
\subsubsection{The normalization error that a polynomial check cannot catch}
Suppose one used the full trace as scalar target map and kept the same scalar target Haar. It would send $x$ to $2Q(x)$. A target cell $2V$ at eight receives the same source volume as $V$ at four. In the base field multiplication by two has integral index four, since $2=\pi^2$ and the residue field has two elements. Thus $\lambda(2V)=\lambda(V)/4$ and the resulting density at eight would be $4\cdot257/128=257/32$. Changing the target label alone fails to repair the normalization. This is a written counterfactual, keeping both Haar measures fixed.
\par
A second change illustrates why the term \emph{coordinate lattice} belongs in the theorem. A basis with a nonunit determinant changes which source coordinates are required to be integral. At a ramified prime such a change can alter the available primitive pivots. The declaration here fixes $1,i$ and uses the coordinate Haar built from that basis. A result for this lattice cannot simply be assigned to every order in the local quadratic algebra. The positive result is sharper than a statement that some lattice has the advertised density.
\subsection{Identifying the global prime}
The formalization names finite places by the height-one prime ideals of $\mathcal O_F$, the global integers of $F$. The type carrying its measure is the ideal-adic completion $F_v$. A local calculation on a convenient presentation of $K$ cannot eliminate this extra type from the statement by notation. We exhibit the actual prime, an isomorphism of completed topological rings and the equality of the two integral sets under that isomorphism. The last step is needed by the original \code{latV}.
\subsubsection{Construction from the spectral norm}
Embed $F$ into $K$ coefficientwise. Its image is dense because rational numbers are dense in $\mathbb Q_2$ independently in both coordinates. The image carries the restricted norm of $K$ and its completion maps continuously and bijectively onto $K$. Addition and multiplication agree on the dense subfield. Their continuity extends those identities to the completion. This gives an explicit ring equivalence agreeing with the original embedding at every global field element.
\par
Pull the local norm valuation back to $F$. Let $A$ be its valuation ring. Every element of $\mathcal O_F$ lies in $A$: it is integral over $\mathbb Z$, hence integral over $A$ as an element of $F$, and $A$ is integrally closed. The contraction to $\mathcal O_F$ of the maximal ideal of $A$ defines an ideal $P$. At the level of global integers the membership test is $|a|<1$. In particular $2\in P$, since $|2|=1/2$, so $P$ is a nonzero prime, as required by the original place type.
\par
Now localize $\mathcal O_F$ at $P$. Every allowed denominator is integral with norm at most one and lies outside $P$. Its norm is one. Elements of the localization belong to $A$. The localization is a discrete valuation ring; the relevant valuation-subring comparison identifies an overring of this rank-one valuation ring with the original valuation ring unless the overring is the full field. The latter alternative fails because $1/2$ has norm two. Thus the $P$-adic and pulled-back valuations are equivalent. They give the same unit ball and induce the same uniform structure.
\par
Equivalence of valuations is the right conclusion. With the normalization extending $|2|_2=1/2$ one has $|\pi|=2^{-1/2}$. With the residue-field normalization $|\pi|_P=1/2$ one has $|2|_P=1/4$. One normalization is a positive power of the other. Neither the neighborhood system nor the integral subring sees that power. Haar volume, in contrast, sees indices of additive subgroups; the index of $2\mathcal O$ is four. Substituting $|2|=1/2$ directly as this Haar scaling would lose a power of two. The implementation transports the lattice and Haar measures themselves, avoiding that normalization trap.
\subsubsection{Why this identifies the unique dyadic place}
The global element $\pi$ is integral because it satisfies $X^2-2=0$. Put $I=(\pi)\subset\mathcal O_F$. The relation $I^2=(2)$ holds in the global ideal monoid. Absolute ideal norms convert it into $N(I)^2=N((2))=2^{[F:\mathbb Q]}=4$. Therefore $N(I)=2$. A quotient of this prime cardinality is a field, giving maximality of $I$. Every prime containing two contains $\pi$, since $\pi^2=2$. It contains $I$ and must equal $I$. In particular the ideal $P$ constructed from the local norm is this unique ideal. The kernel checks uniqueness, ideal factorization and the residue cardinality in separate declarations. The proof avoids a tabulation of all ideals or a prior choice of a global integral basis.
\par
This gives two complementary descriptions of the same place. One is an effective formula for membership in the prime of an integral global element using its local norm. The other identifies its ideal generator and ramification index. The completion comparison uses the first; the interpretation as the unique place over two uses the second. A dependency audit should distinguish mathematical evidence establishing the interpretation from a lemma literally used inside the proof term for the mass.
\subsubsection{The last identification is about a set}
Let $e:F_P\to K$ be the resulting topological ring isomorphism. On $F$ it agrees with the coefficientwise embedding. Both $e^{-1}(\mathcal O)$ and the pinned completion integers are closed and open. They agree on the image of $F$ by the valuation equivalence. Since that image is dense, they agree everywhere. A short proof takes their symmetric difference, which is open and avoids the dense field. It must be empty. In the implementation the set where membership in the two sets agrees is shown closed, and density extends membership in this agreement set. Density by itself would not identify arbitrary subsets.
\par
Push a supplied standard Haar measure $\lambda_P$ forward by $e$. The result is additive Haar and gives $\mathcal O$ volume one because the preimage is exactly the pinned integers. Map each of the six coordinates by $e$. The resulting product transformation preserves the corresponding product measures, and $Q(e x)=e(Q(x))$ term by term. Every sufficiently small cylinder in $K$ pulls back to a suitable measurable neighborhood in $F_P$. In the original basis the lattice condition is membership in the pinned integers at indices $(0,j,l)$. This is exactly the source condition transported by the coordinate map. The final conclusion therefore evaluates \code{latV gb v} on the named $v$. No external isomorphism or equality of orders remains to be supplied by the reader.
\section{The counting mechanism}
Let $N_r(s)$ be the number of $x\in R_r^6$ satisfying $\sum_i x_i^2=s$. Define $P_r(s)$ to count solutions with at least one unit coordinate and $I_r(s)$ those with all six coordinates divisible by $\pi$. These are counts for a single prescribed scalar. A vector occurring in $P_r(s)$ may have several unit coordinates. As sets the two strata partition the solution fiber, and $N_r(s)=P_r(s)+I_r(s)$. We reserve $D_r(s)=N_r(s)/q_r^5$ for the normalized quantity in the main argument.

We first compute $I_{r+1}(2s)$. Put $m=2^r$ and represent a coordinate of an all-divisible vector at the next level as $a+b\pi$ modulo $2m$, where $a$ is even. Divide by $\pi$ before shortening the precision. In coordinates the divided vector retains the pair
\[
   (c,d)=(b,\,a/2)\in \mathbb Z/(2m)\times\mathbb Z/m.
\]
The inverse sends $(c,d)$ to $2d+c\pi$ modulo $2m$. To make $a/2$ precise one takes the standard representative of the even coordinate and halves it. Changing an integer representative of $d$ adds $2m$ to the recovered first coefficient, so the inverse is well defined. This is an explicit bijection to a product with unequal precisions. Both components would not retain full precision after division by $\pi$.

The original quadratic equation now asks only for the reduced pair $(c\bmod m,d)$. Indeed $Q(\pi y)=2Q(y)$, and equality of the two coefficients after multiplication by $2$ modulo $2m$ is equivalent to their equality modulo $m$. For each reduced pair, the first coordinate has exactly two lifts and the second is already prescribed. For $m=8$ and a reduced pair $(3,3)$ the two choices give $6+3\pi$ and $6+11\pi$ modulo sixteen. Both divide to the same class downstairs. Applying the same bijection separately in all six positions gives
\[
                    I_{r+1}(2s)=2^6 N_r(\bar s).
\]
Here $\bar s$ denotes reduction of a target representative to $R_r$. The stronger descent lemma permits any positive coefficient modulus $m$, including choices outside the power-of-two sequence. The regular-measure theorem only needs the displayed dyadic specialization.

At the next rational depth the scalar quotient is four times as large. Its fifth power is $4^5=1024$ times as large. The ratio for the all-divisible part is therefore $64/1024=1/16$. There is a second interpretation in Haar coordinates. Multiplying a source vector by $\pi$ contracts each of six coordinate volumes by $1/2$, while the corresponding target is multiplied by $\pi^2=2$ and its scalar volume contracts by $1/4$. Dividing the new source density by the target volume gives $(1/2)^6/(1/4)=1/16$. This independent accounting predicts the factor from quadratic homogeneity and the two Haar dimensions. The explicit finite bijection determines it for the actual counting problem.

\subsection{Why two divisions are needed for one square step}
One division changes target $2s$ to $s$. The question compares $4^{k+1}$ with $4^k$. It takes two divisions to cross this interval of target scales. At any depth where the primitive part has density $15/8$, subtracting a fixed point $C$ from the recurrence gives
\[
       D(2s)-C = 15/8-(15/16)C + (D(s)-C)/16.
\]
The unique choice canceling the constant term is $C=2$. Iterating twice gives $D(4s)-2=(D(s)-2)/256$. This derivation makes two plausible errors detectable by their predictions. Applying $1/16$ only once between four and sixteen would give $2+1/2048$. Setting the primitive part equal to two would give a fixed point of $32/15$. The measured value and the formal split distinguish both.

\subsection{A primitive-vector bijection}
In a quotient with $2=\pi^2$, the ordinary derivative $2z$ of $z^2$ need not be a unit even when $z$ is. The approach used here is an explicit finite permutation. For unit $z$,
\[
       (z+\pi^3y)^2-z^2=\pi^5(zy+\pi y^2).
\]
For $y,y'$ the difference of the expressions in parentheses is $(y-y')(z+\pi(y+y'))$. The second factor is a unit because $\pi$ is nilpotent in the finite ring. Multiplication by it is injective, hence $y\mapsto zy+\pi y^2$ is injective and therefore surjective on this finite set. Every displacement in $\pi^5R_r$ can be realized. This alone says that a square root exists on the target side of a move. To conclude that the two sets of primitive vectors have equal cardinality requires a simultaneous bijection.

Fix $\delta\in\pi^5R_r$. On the group of units, partition the roots by their square $c$. Whenever the fiber at $c$ is nonempty, the preceding identity supplies a root at $c+\delta$. The displacement $-\delta$ proves the converse. For chosen roots $z^2=c$, $v^2=c+\delta$, multiplication by $v/z$ sends every unit root of $c$ bijectively to a root of $c+\delta$. Gluing these maps over the scalar fibers defines a permutation of units; empty fibers make no contribution. The existence of this permutation suffices. The proof uses classical choice and does not specify a canonical root for each fiber.

Extend the permutation by the identity on the nonunits. On a primitive vector choose its least unit index and apply the permutation only there. All indices retain their unit status after the change. Consequently the inverse finds the same least unit and applies the inverse permutation. Exactly one square acquires the displacement. Applying the rule to every unit coordinate instead would change a vector with $h$ unit coordinates by $h\delta$. Such a rule would fail to send a single source fiber to the intended target fiber. Choosing a pivot without preserving its selection under inversion would likewise leave only a map in one direction.

In this field $8=\pi^6$. Every target $8t$ differs from zero by an allowed displacement. To propagate the magnitude of the primitive contribution to a large quotient, project primitive vectors to coefficient depth five. The oddness of the first coefficient detects units and is preserved under this projection. If one scalar coordinate has $h$ choices above a given residue, a six-vector has $h^6$ choices, while there are $h$ target classes above zero. Each such class is a multiple of $32$, hence of $8$, so the previous permutation makes their primitive counts equal. Double counting and dividing by $h$ gives $h^5$ times the base count in each fine target class. Normalizing by the scalar size to the fifth power removes this factor.

\subsection{The contact value at zero}
At coefficient depth five, the all-vector count at zero is $2^{51}$ and the all-divisible count is $2^{47}$. The difference $15\cdot2^{47}$ divided by $2^{50}$ gives $15/8$. The direct calculation of the subtracted term is informative. For a lifted $y$ satisfying $2Q(y)=0$ the four possible values of $Q(y)$ have pairs of coefficients
\[
             (0,0),\quad(0,16),\quad(16,0),\quad(16,16)
                   \pmod {32}.
\]
The first two bins have density two. The last two have densities $2+1/32768$ and $2-1/32768$. Adding all four cancels the two opposite corrections. Each all-divisible vector has $2^6$ preimages under multiplication by $\pi$ at this same precision. Consequently the count is $(4\cdot2^{51})/64=2^{47}$. This finite count gives the initial weight in the new general primitive theorem. It is a calculation at a zero residue in a finite ring. No regular-fiber estimate is invoked at the singular scalar $0\in K$.

\subsection{A four-case calculation that identifies the two signs}
The entire primitive calculation can be read from a small group algebra. At uniformizer depth five write \(X^8=Y^4=1\), with \(X^aY^b\) denoting the additive address of \(a+b\pi\). The nonunit and unit square histograms are respectively
\[
 Z=4(1+X^2+X^4+X^6),\qquad U=8X(1+X^2Y^2).
\]
The primitive histogram is the sum of \(\binom6m Z^{6-m}U^m\) for \(1\leq m\leq6\). For \(1\leq m\leq5\), the nonunit factor distributes the real coefficient over its parity class and half of the unit factor's terms occupy each even second coefficient. The coefficient at every eligible address is \(2^{21}\binom6m\). The odd values of \(m\) give normalized density \(2\); the positive even values less than six give \(15/8\). The term with six units is supported at addresses \((6+2\ell,2\ell)\) with coefficient \(2^{18}\binom6\ell\), summed over \(0\leq\ell\leq6\) modulo the address sizes. At \(2u\), this adds \(1/8\) exactly when the second coefficient of \(u\) is even. At \(4\mathcal O\) the real address requires odd \(\ell\) and the second address requires even \(\ell\), so the term vanishes.

The count for units with even second coefficient is \(2\) at depths two and three, and it is zero for units with odd second coefficient. At depth four the histogram formulas are \(Z=4(1+X^2)\) and \(U=4X(1+X^2Y^2)\) with \(X^4=Y^4=1\). The mixed coefficient is \(2^{16}\binom6m\), with the same normalized densities and the same correction at \(2u\). The independent program \code{dilates/editorial_anchors.py} checks all 60 addresses at depths two through five by integer convolution. The primitive translation argument propagates the depth-five counts to finer balls.

\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Residual target & Even second coefficient of \(u\) & Odd second coefficient of \(u\) \\
\midrule
\(u\), primitive & \(2\) & \(0\) \\
\(2u\), primitive & \(2\) & \(15/8\) \\
\(2u\), with the divisible part & \(17/8\) & \(15/8\) \\
\(4\mathcal O\), primitive & \(15/8\) & \(15/8\) \\
\bottomrule
\end{tabular}
\end{center}

Common division shifts the target from \(2^j u\) to \(2^{j-1}u\) and multiplies its density by \(1/16\). Starting from \(17/8\) and \(15/8\) at \(j=1\), the affine recurrence with primitive term \(15/8\) has fixed point \(2\). Thus the written finite argument gives \(2\pm 2/16^j\) at \(d\geq2j+2\) for every \(j\geq1\). At \(j=2k\) this recovers the main shell formula. The Lean endpoint cited in this paper is for \(j=2k\). The intermediate odd \(j\) values here follow from the written finite argument.

The same calculation identifies where the gap sits at every scale. A stratum with minimum coordinate valuation \(h\) has contribution \(16^{-h}\) times the primitive density at \(2^{j-h}u\), at depth \(d-2h\). Thus the parity difference comes from \(h=j-1\) and \(h=j\), with \(2/16^j\) from each. The first difference comes from the six-unit correction. The second comes from the unit-level obstruction. This explains why the two changes observed at target four persist with equal magnitude under dilation.

\section{The two signs at all coefficient depths}
The induction tracks two natural numbers. Let $e$ be the exponent in target $2^e$ with $e\ge2$, and write $r=e+1+n$ for the coefficient depth, $n\ge0$. The result in cleared integer form is
\[
  16^e N_r(2^e)=(2\cdot16^e+2)\,q_r^5 .
\]
The pair $(e,r)$ moves to $(e+1,r+1)$, leaving $n$ fixed. The need to change the precision at the same time as the target is essential. Using the previous finite count at the new depth may accidentally give the same rational answer once stabilization has begun. It does not follow from the descent bijection, which drops one coefficient digit.

The earlier theorem at four covers $r\ge5$. Two smaller quotients must be supplied to start the sharp induction. The first step at $r=4$, target eight, lies below the cutoff of the general primitive lemma. A separate finite value fills this single gap. The three required cardinalities are
\begin{center}\small\begin{tabular}{rrrr}\toprule
$r$ & Target & Number of solutions & Density\\\midrule
3 & 4 & $2{,}155{,}872{,}256$ & $257/128$\\
4 & 4 & $2{,}207{,}613{,}190{,}144$ & $257/128$\\
4 & 8 & $2{,}199{,}560{,}126{,}464$ & $4097/2048$\\\bottomrule
\end{tabular}\end{center}
These values come from coarsening the previously certified $32$-coefficient census. For a modulus $M=2^r$ dividing $32$, let $h=(32/M)^2$. Add the fine counts of all target classes reducing to the desired coarse target and divide by $h^6$. An arbitrary coarse solution has $h^6$ vector lifts, exactly as many as any other coarse solution. Although the sum is over target lifts, the divisor counts \emph{vector} lifts. Dividing by $h$ would yield a mean of fine raw counts, a different quantity. The resulting low-count equations are reduced by Lean's kernel.

At larger levels the primitive part contributes $15/8$ and the divisible part contributes one sixteenth of the preceding density. The cleared identity propagates using only natural-number addition and multiplication. In particular there is no issue of dividing by a potentially vanishing element of $R_r$. Substituting $e=2k$ gives $r=2k+1+n$ and $16^{2k}=256^k$. Because the individual rows of this induction are exact, it proves the tail of each sequence of counts. It does not estimate an error tending to zero.

\subsection{A signature for premature stabilization}
At $2\leq r\leq2k$, the scalar $4^k u^2$ reduces to zero in $R_r$ for every integral $u$. At those precisions the normalized zero-bin count is exactly two. To prove this for every $r$, check the initial zero bins at $r=2,3,4$ and use the same decomposition at zero above them. A primitive weight of $15/8$ and a divisible weight of $(1/16)\cdot2$ reproduce exactly two. A formal strict inequality at $r=2k$ therefore rules out a smaller universal threshold among the coefficient quotients. In particular the stable value at sixteen begins at $r=5$. This is a theorem about finite precision that is stronger than existence of a cofinal tail suitable for the measure theorem.

The fact that the zero bin has density two at arbitrarily great precision is conceptually different from the value of an assigned singular disintegration. The numerical sequence of tubes around zero has a limit, whereas the original pointwise regularity theorem has the hypothesis $s\ne0$. Each $4^ku^2$ satisfies that hypothesis. Zero does not satisfy it. Even a theorem identifying all the nonzero regular densities in a punctured neighborhood would leave open what convention or additional theorem identifies the measure at the center.

\subsection{The opposite sign and its obstruction}
\label{sec:companion-fiber}
The earlier edition determined the companion child at the precision where it first differs from the square child. A single child count, even one proved in Lean for every scale, cannot identify a pointwise measure without control of the finer neighborhoods of the \emph{same} target. The companion theorem provides that control and the original-measure transport in Lean. We first explain how the cutoff arises in uniformizer coordinates, then give the coefficient-cylinder argument used in the checked proof.

\subsubsection{The companion representative}
Write $c=1+\pi$. This is a unit of $\mathcal O$, with inverse $\pi-1$. It specifies a target family $4^kcu^2$ in the original completion, using the uniformizer identified in the local-field construction below. For every integer $k\geq 1$, integral unit $u$, normalized scalar Haar measure $\lambda$, and admissible family $m$ as above, the checked conclusion is
\begin{equation}
  m_{[4^kcu^2]}(L)=2-\frac{2}{256^k}.
  \label{eq:companion-mass}
\end{equation}
For the finite part of the proof, let $N_d(t)$ be the number of solutions in $(\mathcal O/\pi^d)^6$ with $Q(x)=t$ modulo $\pi^d$, and set $\rho_d(t)=2^{-5d}N_d(t)$. This normalization agrees with $D_r$ at $d=2r$. We prove permanence at the first resolving precision:
\[
  \rho_{4k+1}(4^kcu^2)=2,\qquad
  \rho_d(4^kcu^2)=2-\frac{2}{256^k}\quad(d\geq 4k+2).
\]
The predecessor value differs from the tail, so $4k+2$ is the least depth at which a permanent tail starts. The proof holds a target fixed when comparing depths. It uses the scale parameter only after the base target is understood.

\subsubsection{Why one valuation stratum disappears}
The target $c$ is not represented even modulo the rational element $2=\pi^2$. The coefficient of $\pi$ in $(a+b\pi)^2$ is $2ab$, and sums of such coefficients are zero modulo $2$. The corresponding coefficient of $c$ is one. The obstruction concerns sums of any number of squares and is stronger than the failure of $c$ to be a single square.

At the base target $4c$, consider a tuple at precision $d\geq 6$. If every entry is divisible by $2$, write $x=2y$ and divide the congruence by $4$. Then $Q(y)=c$ modulo $\pi^{d-4}$, which reduces to the impossible congruence modulo $\pi^2$. Thus each solution either has a unit coordinate, or has every coordinate divisible by $\pi$ and at least one coordinate of exact valuation one. In the second case, division by $\pi$ gives a primitive tuple at residual target $2c$ and depth $d-2$. Here primitive means that at least one entry is a unit. In either case we have an exact partition of the solutions at the fixed target.

At later precision the primitive count needs no special information about $4c$ or $2c$. Fix a residue modulo $\pi^5$. Every primitive solution at depth five has $2^{6(d-5)}$ coordinate lifts to depth $d$. Their target values lie in the $2^{d-5}$ classes refining the chosen residue. The first-unit permutation of the primitive-vector argument gives a bijection between any two such target fibers. The permutation changes $Q$ by a prescribed multiple of $\pi^5$, preserves primitivity, and carries the whole parent fiber to itself. The equal refinement counts therefore grow by $2^{5(d-5)}$. This is exactly the growth of the density denominator. The primitive contribution is constant throughout the tail $d\geq 5$ in each depth-five target class.

This proves stability of both surviving strata at $4c$ for $d\geq 7$, because the one-divisible stratum needs $d-2\geq 5$. An additional argument is needed for the step from depth six to depth seven. The five-digit shift for unit squares does not reach this step in the residual coordinates.

\subsubsection{The exceptional lift in uniformizer coordinates}
At the residual target $2c$, pass from depth four to depth five. Modulo $\pi^4=4$ the coefficients of the target are $(2,2)$. If $a+b\pi$ is a unit, then $a$ is odd. Consequently
\[
 a^2+2b^2-2ab\equiv 1\pmod{4},
\]
because $a^2\equiv 1$ and $2b(b-a)$ is divisible by four. A tuple of six units would have the difference between the two coefficients of its sum equal to $6\equiv 2\bmod 4$. The target has coefficient difference zero. Every residual solution modulo four therefore contains a nonunit coordinate.

On a primitive solution over the parent residue at depth five, select the first nonunit coordinate $y$. Adding the rational element $2$ keeps that coordinate a nonunit. It changes its square by
\[
 (y+2)^2-y^2=4(y+1)\equiv 4\pmod{\pi^5},
\]
since $\pi\mid y$. The perturbation exchanges the two target children of the parent modulo $\pi^4$. It leaves the selected coordinate index unchanged, and subtraction of $2$ in the same coordinate supplies the inverse. Primitivity is preserved because no coordinate crosses the unit threshold. Thus the two child fibers have equal cardinality. Across all coarse tuples the $2^6$ lifts per tuple split evenly, so each child receives $2^5$ times the coarse count. This supplies the denominator factor and proves equality of the two normalized primitive counts at the residual depths four and five.

The finite computation at $4c$ in the first edition gives $N_6(4c)=2{,}139{,}095{,}040$. With denominator $2^{30}$, the ratio is $255/128$. The nonunit-coordinate lift carries that value to depth seven, and the primitive-tail argument carries it to every later depth. At depth five the two branches have the same center, since $4c-4=\pi^5$, and the measured ratio is two.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}r r r r@{}}
\toprule
Scale $k$ & Uniformizer depth $d$ & Square ratio & Companion ratio \\
\midrule
1 & 5 & $2$ & $2$ \\
1 & 6, 7, 8, 9 & $257/128$ & $255/128$ \\
2 & 9 & $2$ & $2$ \\
2 & 10, 11, 12 & $65537/32768$ & $65535/32768$ \\
\bottomrule
\end{tabular}
\caption{Direct integer convolution at the base target and at the first higher scale. The shared predecessor and the opposite deviations at the resolving digits distinguish choice of target from refinement of its neighborhood.}
\label{tab:companion-controls}
\end{table}

At depth nine the companion's normalized contributions from minimum valuations zero, one and two are $15/8$, $15/128$, and zero. The last entry tests the modulo-two obstruction after division by $2$ in the coordinates. The direct histogram convolution in the edition package counts square residues and takes their sixth additive convolution. At the base precision it agrees with the independently computed finite Fourier counts. Table~\ref{tab:companion-controls} shows the finite controls. The bijection gives a direct explanation of the lift. The Lean route below obtains a stronger cylinder statement from a small finite census and exact bijections at all later precisions.

\subsubsection{The checked companion cylinder}

Put $S_r=\mathcal O/(2^r)$ and let $C_r(t)$ count all six-tuples over $S_r$ with sum of squares $t$. Let $A_r(t)$ count only primitive tuples. The denominator for either normalized count is $D_r=4^{5r}$. In the checked argument the variable is a target class $w\in S_r$. We count the entire family
\[
T_{j,r}(w)=2^j(1+\pi)+2^{j+1}w,
\qquad r\geq j+1,\quad j\geq2.
\]
Two points in this family can separate at arbitrarily fine depth. Their counts at a common precision still agree. This stronger formulation matters because the second coefficient child of an odd-depth ball generally has a center different from the original target.

The finite anchors for the residual target $2(1+\pi)$ are the following. The entries at $r=3$ are represented as pairs of coefficients modulo eight. The factor four in $2(1+\pi)+4w$ kills every bit of $w$ except the two coefficient parities.

\begin{center}
\begin{tabular}{@{}r l r r@{}}
\toprule
$r$ & Target addresses & Count at each address & Normalized count \\
\midrule
2 & $(2,2)$ & $1{,}966{,}080$ & $15/8$ \\
3 & $(2,2),(2,6),(6,2),(6,6)$ & $2{,}013{,}265{,}920$ & $15/8$ \\
\bottomrule
\end{tabular}
\end{center}

The projection identity used to certify the table is $C_r(t)h^6=\sum_{z\mapsto t}C_5(z)$, where $h=4^{5-r}$ and the counts on the right come from the certified census modulo $32$. It counts all lifts of each coarse solution in six independent coordinates. The residual obstruction shows that every entry in the second row is already a primitive count. In particular, the calculation certifies equality of \emph{four} bins. Equality of just the two bins visible to one odd-depth calculation would leave two other coefficient refinements unaccounted for.

For a primitive vector, choose the first unit coordinate in the coefficient quotient. The checked permutation on that coordinate changes the target by an arbitrary multiple of eight while preserving primitivity and the parent residue. Given $r=3+n$, there are $h=4^n$ scalar lifts per class modulo eight. The $h^6$ lifts of each coarse vector give equal counts over $h$ target bins, so $A_r(t)=h^5 A_3(\bar t)$. The argument uses a weaker modulus for the shift than the five-uniformizer-digit argument above. Certifying the four bins pays for that choice at the base and gives a single lift theorem for every coefficient depth. Division of an all-divisible vector would lead to $1+\pi+2w$ in the smaller quotient, and its $\pi$ coefficient remains odd. Thus the entire residual count at $2(1+\pi)+4w$ is $15/8$ at every coefficient depth $r\geq2$.

At $4(1+\pi)$ the coarse total is $2{,}139{,}095{,}040$ modulo eight. Subtracting the all-divisible part $64\cdot1{,}966{,}080$ leaves $2{,}013{,}265{,}920$, again $15/8$ after normalization. Perturbation by $8w$ remains in that primitive class forever. For $j\geq3$ the same method uses the coarse zero bin, whose primitive contribution is also $15/8$. The checked count therefore has the natural-number form
\[
 16^j C_r(T_{j,r}(w))+2D_r=2\cdot16^j D_r .
\]
It retains the sign of the deficit without natural-number subtraction. The earlier density enters after a factor of $1/16$ for each division by $\pi$. Substituting $j=2k$ makes $16^j$ exactly $256^k$.

\subsection{Extending the positive count to every allowed unit}
Let $S_r=\mathcal O/(2^r)$ and let $C_r(t)$ be the full count of six-tuples in $S_r^6$ whose squares sum to $t$. Write $A_r(t)$ for the primitive count, meaning at least one unit coordinate, and $D_r=4^{5r}$ for the normalization. The two classes at a general power $2^j$ have representatives
\[
t_{j,r}^{\epsilon}(w)=2^j(1+\epsilon\pi)+2^{j+1}w,\qquad w\in S_r.
\]
At $r=j+1$ the perturbation vanishes. The earlier positive proof therefore covers this one coefficient depth without distinguishing perturbations. At every finer depth $r\geq j+2$ the perturbation can become visible. Knowing the count of $2^j$ alone would leave the other targets undetermined. The previous companion argument had already proved uniformity of the negative class. The positive lift establishes uniformity of the positive class at all its finite refinements.

The equality compares two fibers at the same $r$ and the same exponent $j$. Let $I_r(t)$ count tuples whose entries are all divisible by $\pi$. The split $C_r=I_r+A_r$ is exact. In $S_{r+1}$, the old descent theorem gives
\[
 I_{r+1}\bigl(t_{j+1,r+1}^0(w)\bigr)
 = 64\,C_r\bigl(t_{j,r}^0(\bar w)\bigr).
\]
The bar denotes reduction of both coefficients to the smaller quotient. Every divided vector has two coordinate lifts per coordinate, giving $64$. As $D_{r+1}=1024D_r$, the ratio contracts by $1/16$ along this part. The proof compares the all-divisible counts on the two perturbations by comparing their residual fibers. It compares the primitive counts separately at the current precision.

A primitive count at $r\geq3$ depends only on the target modulo eight. The existing first-unit permutation shifts a primitive tuple's square sum by any multiple of eight and preserves the primitive subtype. Quantifying over every perturbation requires attention at $j=0$ and $j=1$. At these exponents, the difference between two positive-class targets can be nonzero modulo eight. At $j\geq2$, their difference is divisible by eight immediately. All higher refinements then reduce to the two small exponents by descending one $\pi$ in each coordinate.

\subsection{The coarse positive certificate}
The finite checks at the two small exponents address the exact gaps in the descent. Their results are listed per target address, with addresses written as real and $\pi$ coefficients.
\begin{center}
\begin{tabular}{@{}r l r r@{}}
\toprule
Modulus & Target family & Addresses & Count per address \\
\midrule
4 & $1+2w$ & 4 & $2{,}097{,}152$ \\
8 & $1+2w$ & 16 & $2{,}147{,}483{,}648$ \\
8 & $2+4w$ & 4 & $2{,}281{,}701{,}376$ \\
\bottomrule
\end{tabular}
\end{center}
Modulo eight the sixteen addresses for $1+2w$ have odd real coefficient and even $\pi$ coefficient. The four for $2+4w$ lie in $\{2,6\}\times\{0,4\}$. Multiplication by two or four kills the higher bits of the free coefficients in the specified quotient. Lean computes the twenty-four projected counts using the inherited certified census modulo $32$. Each projected total is a sum over fine targets, divided by the sixth power of the size of one scalar reduction fiber. The sixth power accounts for independently lifting all six input coordinates.

At $j=0$, an all-divisible tuple has square sum zero upon reduction modulo $2$, while the target $1+2w$ has residue one. Thus the entire count at this target is primitive. Its normalized value is two at $r=2$, and each of the sixteen residues has primitive density two at $r=3$. The general primitive lift from modulus eight therefore gives total density two for all $r\geq2$.

At $j=1$, the count modulo eight is $17/8$ after normalization. The divided contribution comes from the $j=0$ target at $r=2$, with density two. Its contribution is $(1/16)\cdot2=1/8$. The primitive part of each of the four bins is consequently two. The primitive lift propagates this equality to every $r\geq3$. The companion class behaves differently at these same exponents. Its residual $1+\pi+2w$ has no representations, and its $j=1$ count is $15/8$ with zero all-divisible contribution. Keeping both $j=1$ primitive densities explicit explains why the two families separate even before the first scale in the main theorem. At $j=2$, the primitive density is $15/8$ for each branch. The gap $1/64$ between the two full masses at scale one has two equal parts. The density of tuples of minimum valuation exactly one is $1/8$ on the positive branch and $15/128$ on the negative branch. Their difference is $1/128$. Tuples divisible by two contribute another $1/128$ to the positive branch and zero to the negative branch. The missing all-two-divisible stratum accounts for half the difference between the branches. The smaller primitive count after one common division accounts for the other half.

For $j\geq2$, write $t_{j,r}^0(w)-t_{j,r}^0(0)=2^{j+1}w$. The primitive counts agree modulo eight, and the all-divisible counts agree by induction on $j$ using the preceding formula. At the resolving precision the perturbation vanishes directly. This proves
\[
 C_r\bigl(t_{j,r}^0(w)\bigr)=C_r(2^j) \quad (r\geq j+1).
\]
It compares the entire resolved positive cylinder to its central address. The previously checked square formula, at $j=2k$, then supplies the positive sign on every coefficient digit. The companion cylinder theorem supplies the negative sign for the same range of $r$.

\section{Sharp stabilization and the original measure}
At even depth $d=2r$, a target ball is a single coefficient cylinder. At odd depth $d=2r+1$, it is the disjoint union of two coefficient cylinders at depth $2r+2$. Their center difference is $2^r\pi$. When $d\geq4k+2$ and $d$ is odd, $r\geq2k+1$. The shift $2^r\pi$ is therefore an allowed perturbation inside the resolved cylinder for either residue choice. Both children give the same ratio. Summing their tube volumes and scalar volumes gives that ratio on the original odd-depth ball.

For the preceding depth, the identity
\[
4^ku-4^k=\pi^{4k+1}(\epsilon+\pi w)
\]
identifies the whole target ball with the earlier square-centered ball as sets. Its ratio is exactly two. This positive finite-volume ball rejects any proposed permanent cutoff below $4k+2$. One digit later, the two children are precisely the two classes of the unit. Their scalar measures are equal by translation invariance, so their opposite deviations give mean two over the predecessor. The least precision at which a class becomes visible is also the least precision at which that class's own ratio becomes permanent.

\subsection{From the measured neighborhood to the actual shell}
The original valuation condition is formulated in Lean as equality of $v(s)$ and $v(4^k)$ in the completion's multiplicative value group. Dividing $s$ by $4^k$ yields a value-one element and hence a unit of the original valuation ring. Multiplying by any such unit gives the converse. The proof therefore ranges over the actual shell, including targets whose units have arbitrary $2$-adic coefficients. The global ideal generated by the integral root is the named dyadic prime. The adic valuation of that root is therefore the value-group exponential of $-1$. The root has fourth power four. Through the canonical embedding into the completion this identifies $v(4^k)$ with the value-group exponential of $-4k$, the multiplicative encoding of the normalized additive valuation $4k$. The declaration \code{UnitTransport.valuation_exponent} checks this normalization and \code{UnitTransport.exact_range_at_exponent} states the result using the numerical exponent.

The original completion equivalence transports the unit into the model order, where its residue determines the density. The pointwise argument then fixes $s$ and places arbitrarily small measurable coefficient cylinders inside the neighborhoods of the original regular-fiber estimate. The exact model tube ratio survives the coordinate product transport. The scalar division and the original lattice equality use the same Gaussian datum $J=I_3$ and the same coordinate lattice throughout. Both choices of residual unit can be transported back to original units, so the set of possible masses has two elements. The theorem separately checks that the two extended real numbers are distinct.

The principal checked declarations are \code{RamDilate.UnitClass.same_as_square}, \code{RamDilate.UnitClass.all_late}, and \code{UnitTransport.exact_range}. The endpoint \code{UnitTransport.original} selects the value for a specified original unit. The sharp cutoff uses \code{RamDilate.UnitClass.}\allowbreak\code{sharp_stabilization}. The existential theorem \code{UnitTransport.realized} fixes one admissible family before quantifying over all positive scales.

\subsection{Turning a finite fiber into a Haar tube}
There are now three rings in play: the global field, its local integer subring, and a finite residue ring. Write $\iota:\mathcal O\to K$ for the inclusion and $d_j:\mathcal O\to S$ for coefficientwise reduction modulo $2^j$. It is a surjective ring map: each residue coefficient lifts to a $2$-adic integer. Put $C_j(t)=\iota(d_j^{-1}\{t\})$. These cells are disjoint and their union is $\mathcal O$. Each is open and compact. One can see this by mapping into the product $\mathbb Q_2\times\mathbb Q_2$ along the coefficient homeomorphism, where each factor is an ordinary $2$-adic residue ball.
\par
Every cell has the same normalized scalar Haar volume. To compare $C_j(t)$ and $C_j(t')$, lift $t'-t$ and translate by its image under $\iota$. This argument uses additivity and surjectivity; it does not require that the cell centers be units. Their number is $q=(2^j)^2$. Finite additivity and $\lambda(\mathcal O)=1$ therefore give $\lambda(C_j(t))=1/q$. Positivity and finiteness become available together; this is important when one later cancels a cell volume in an ordinary real inequality.
\par
The source event $x\in\mathcal O^6$, $Q(x)\in C_j(4)$ decomposes into boxes indexed by good residue tuples. The forward implication uses injectivity of $\iota$ and the ring-homomorphism property of $d_j$. Conversely any six lifts of a good tuple satisfy the target-cell condition. Distinct residue tuples give disjoint boxes because at least one coordinate differs. Each box has product volume $q^{-6}$, so
\[
   \lambda^6\{x\in\mathcal O^6: Q(x)\in C_j(4)\}
        =C_6(4;S)q^{-6}.
\]
At $j=k+5$ the proven count is $(257/128)q^5$. Multiplying yields $(257/128)q^{-1}=(257/128)\lambda(C_j(4))$. The right side has the exact Haar measure that will occur in the original ratio theorem.
\subsubsection{Checking the indexing of six variables}
The finite recursion uses functions from $\{0,\ldots,5\}$ to $S$. The coordinate theorem naturally uses a pair of indices, one for a Hermitian column and one for a coefficient of $1,i$. An explicit bijection between $\mathrm{Fin}\,3\times\mathrm{Fin}\,2$ and $\mathrm{Fin}\,6$ preserves sums by permutation. Flattening all Hermitian entries is harmless only after proving the scalar quadratic form agrees under this bijection. A transpose or conjugation can matter for a general Hermitian matrix. The $2I$ trace identity provides the precise reason a simple permutation works here.
\par
This separation of finite arithmetic from Haar geometry suggests a reuse principle with explicit conditions. Another discrete valuation ring with a finite quotient, Haar-one integral lattice, and a different quadratic form can reuse the disjoint-box argument if its reduction map preserves the target polynomial. It must supply its own finite counts and a cofinal family of measurable target neighborhoods with positive volume. Neither the exponent in the finite count nor its leading coefficient is supplied by disjointness alone.
\subsection{Inside the original ratio theorem}
The universal conclusion of this experiment relies on a distinction in the original definition which one can see by opening the proof of the set formula. The underlying fiber-family predicate has three clauses. First, each member is supported where the Gram map takes its specified value and where the source is regular. Second, integrating that family against the target measure reconstructs integrals against the source measure on the regular locus. Third, for the prescribed compactly supported continuous tests on that locus the resulting integrals vary continuously on regular targets. The first two clauses give an integral representation. The third is what makes a prescribed regular point accessible to a shrinking-neighborhood argument.
\par
For rank one, the determinant of a Hermitian matrix is its single entry. A nonzero scalar target gives an invertible entry in the scalar tensor direction. Thus on neighborhoods avoiding zero, any source point sent into the target neighborhood belongs to the regular locus. This is the step in \code{mass_eq_lintegral} that justifies dropping the regular-source restriction inside an indicator integral. Without it, a tube-volume computation on the entire lattice could include a singular contribution that the disintegration only reconstructs after removing the singular locus.
\subsubsection{Why support is used a second time}
After disintegrating the source indicator, one still has a lattice-and-tube indicator inside each fiber integral. If the fiber's scalar belongs to the target set, the Gram condition holds almost everywhere for that member and the integral is its full lattice mass. If the scalar lies outside the target set, the event is contained in the complement of its support and the integral is zero. These two cases give the exact integral of $m_S(L)$ over the appropriate subset of Hermitian targets. Support here is a measure-zero statement, so demanding that every point of a chosen set-theoretic representative satisfy the condition would introduce an unnecessary stronger premise.
\par
The scalar coordinate on one-by-one Hermitian matrices is half trace. The proof uses the identity that its target preimage has \code{coordHerm} volume $\lambda(V)$. Source disintegration alone does not give this normalization. If the distribution on Hermitian targets were represented with a determinant factor, the expression for the mean lattice mass would acquire that factor. In rank one the diagonal coordinate and the zero-dimensional off-diagonal indexing set make this pushforward particularly transparent.
\subsubsection{From continuous tests to a bound on every small set}
The indicator of a compact open lattice is continuous because it is locally constant on the lattice and its open complement. It has compact support. The original theorem uses these facts to apply its continuous-density result for the fiber integral, together with local finiteness to bound each lattice mass. It obtains continuity of the real-valued mass $c(t)$ near the regular scalar of interest. Shrink the neighborhood to avoid zero, have finite Haar volume, and satisfy $|c(t)-c(s)|<\epsilon$. Integrating the upper and lower pointwise bounds over a measurable subset $V$ gives
\[
 (c(s)-\epsilon)\lambda(V)\leq \mu_W(\mathrm{tube}(V))
              \leq(c(s)+\epsilon)\lambda(V)
\]
in ordinary real values. In the extended-nonnegative proof the lower bound is truncated at zero when necessary. The paper's application uses the resulting absolute-value estimate. It does not silently replace pointwise continuity with a differentiation theorem holding only almost everywhere.
\par
This source reading also explains why our cofinal test works although the finite calculation never evaluates an arbitrary measurable target set. The original statement controls \emph{every} measurable subset of its chosen neighborhood. We are free to insert one advantageous subset there. A version permitting only one unspecified measurable subset might choose a different cell from the one we can count. Conversely the numerical experiment may provide exact volumes on many explicit cells, but without cofinality all could fall outside the neighborhood supplied for a sufficiently small tolerance. The alignment of these two quantifiers is load-bearing.
\subsubsection{A counterexample to an almost-everywhere shortcut}
Consider the identity map on a nondiscrete local field with Haar measure and the natural family of point masses $\delta_t$. Change the family at the single point four by replacing $\delta_4$ with twice $\delta_4$. Every member still has support in its own fiber, and integration over the base field still reconstructs source integrals because the scalar singleton has Haar measure zero. Yet the mass of any test lattice containing four has doubled at four. Continuity of the fiber integral against a compact open test fails there. This example explains why the pointwise continuity argument in the pinned proof is essential even when the arithmetic has determined all tube volumes exactly; it is a written logical control, separate from the Lean calculation.

\section{Target four as a check on the geometric identification}
The shell law gives the mass on the whole coordinate lattice. The target-four calculations supply two other checks on this identification. A valuation partition locates every part of the full mass. Explicit charts test what happens when the same subset of the lattice is measured in different coordinates. Their roles differ. The first check accounts for the density globally on the lattice; the second tests the local measure and its normalization.

\subsection{Locating the excess}
For a solution at four let \(j\) be the minimum of its six uniformizer valuations and let \(p\) be the first coordinate attaining that minimum. The condition \(j\ge3\) would make the sum divisible by \(\pi^6\); the target has valuation four. For a residue tube of depth at least five, the same argument excludes \(j\ge3\). For each \(j\) and \(p\), require \(x_q\in\pi^{j+1}\mathcal O\) for \(q<p\), \(v_\pi(x_p)=j\), and \(x_q\in\pi^j\mathcal O\) for \(q>p\). These compact open conditions are disjoint and exhaustive on the tube. The table uses \(\lambda(\mathcal O)=1\). The counts at depths eight, nine and ten agree after their respective normalizations.

\begin{center}
\small
\begin{tabular}{@{}r r r r r r r r@{}}
\toprule
\(j\) & \(p=1\) & \(p=2\) & \(p=3\) & \(p=4\) & \(p=5\) & \(p=6\) & Total \\
\midrule
0 & \(15/16\) & \(1/2\) & \(1/4\) & \(1/8\) & \(1/16\) & \(0\) & \(15/8\)\\
1 & \(17/256\) & \(1/32\) & \(1/64\) & \(1/128\) & \(1/256\) & \(0\) & \(1/8\)\\
2 & \(1/256\) & \(1/512\) & \(1/1024\) & \(1/2048\) & \(1/4096\) & \(1/4096\) & \(1/128\)\\
\bottomrule
\end{tabular}
\end{center}

At \(p=6\) and \(j=0\) or \(1\), the sole least-valuation coordinate forces the valuation of the sum to be \(2j\). This explains the two zeros. At \(j=2\), divide \(x\) by \(2\). The resulting constraint is target one with a primitive vector, and the density is \(2/256=1/128\). The strata \(j=0,1\) together contribute exactly two. For the companion target \(4(1+\pi)\), the same division leads to the obstructed unit residue. Thus the contribution of this last stratum falls from \(1/128\) to zero. The total difference is \(1/64\). The other \(1/128\) is the loss in the \(j=1\) stratum, where the residual target changes from \(2\) to \(2(1+\pi)\). This identifies two physically separate changes behind the sign.

The valuation ledger is a finite certificate in Lean. Its limiting interpretation for the individual entries uses the written refinement argument in the earlier target-Haar study: one partitions by the fixed first minimum index and lifts the target digits within that restricted domain. The table also has a direct independent integer census. The two branch measures on the whole lattice are checked in Lean by the shell endpoints irrespective of how that table is established.

\subsection{A change of scalar label and a change of Haar measure}
Consider \(j(s)=is\), and put \(C=4+8\mathcal O\). Since \(8=\pi^6\), the scalar target Haar gives \(C\) volume \(1/64\). Its tube in the Gaussian source has volume \(257/8192\). Transporting target Haar by \(j\) gives \(j(C)\) volume \(1/64\), so the corresponding tube ratio stays \(257/128\). The coefficient label by itself preserves the measured ratio.

The split-skew convention imposes a separate constraint. Fix \(B=\mathcal O+\mathcal O i\) with Gaussian source Haar volume one. Use the trace-one element \(1/2\) in the relative algebra, so the split sends \((is,it)\) to \(s/2+it\). Relative to the transported scalar measures, the preimage of \(B\) in scalar coordinates is \(2\mathcal O\times\mathcal O\), of volume \(1/4\). Doubling each of the two skew coordinate measures changes the product by four and makes the decomposition agree with the fixed Gaussian Haar. In particular the split target measure of \(j(C)\) is \(1/32\). The unchanged tube volume now gives \(257/256\). For the cofinal family of compact opens, the scaling factor is the same. The prior checked lemma transports a regular family so as to compensate for this change of target measure.

An integral trace-one requirement would invalidate this use of the split as an instance of the readable edition's integral-place contract. Every element of \(B\) has trace in \(2\mathcal O\); the field element \(1/2\) is outside \(B\). The trace-one element is legitimate for the field-chart experiment and cannot serve as an integral witness. The chart computations below use the original integral vector lattice and apply the split measure as a specified rescaling. They do not require substituting this place into a theorem whose hypotheses include an integral trace-one element.

\subsection{Two charts on the same box}
Let \(p=(-6/5,8/5,0,0,0,0)\); then \(Q(p)=4\). Hold fixed the box with widths \(128\mathcal O\) in the first coordinate and \(32\mathcal O\) in the other five coordinates. Its target image is \(4+512\mathcal O\). The derivative with respect to the first pivot has normalized absolute value \(1/16\), while the derivative with respect to the second has value \(1/256\). For example \(2x=-12/5\) at the first center has uniformizer valuation four, and \(2y=16/5\) at the second has valuation eight. The inverse derivatives weight the two charts by \(16\) and \(256\), respectively. Their transverse volumes are \(4^{-25}\) and \(4^{-27}\). Hence
\[
  16\cdot4^{-25}=256\cdot4^{-27}=2^{-46}.
\]
This equality of masses is necessary for compatibility. The earlier overlap replay checks the stronger equality of the pushforward measures on every Borel test on the intersection. The relation between pivot responses has a factor of sixteen in the opposite direction to the ratio of the inverse-derivative weights. Using a common weight for both chart descriptions would fail this test even at a fixed center and fixed physical box.

Widen only the second width to \(16\mathcal O\). In translated and scaled coordinates the normalized second pivot becomes \(z+z^2\). Its image is \(\pi\mathcal O\). Over the residue field with two elements both residues give zero. For a right-hand side in \(\pi\mathcal O\) each residue lifts uniquely since \(1+2z\) is a unit. The two branches are interchanged by \(z\mapsto-1-z\). The other five coordinates contribute a shift in \(2\mathcal O\), contained in \(\pi\mathcal O\), so they preserve the image rather than filling the missing half. The resulting physical target image is \(4+256\pi\mathcal O\). Each branch has the smaller chart's mass at four, giving total scalar density \(2^{-45}\) and split density \(2^{-46}\). At the centered spectator coordinates the two physical second-coordinate roots are \(8/5\) and \(-8/5\).

The earlier Lean replay checks the normalized image, the two sheets above an admitted value and their tube weights. The direct physical Haar conversion for the enlarged box uses the written affine width calculation. At normalized depth five, the independent six-coordinate census sees \(512\) occupied and \(512\) empty addresses, with \(2^{51}\) solution vectors in each occupied address. This finite statistic tests the image formula on the declared quotient. The image and the two roots in the integral order are separate formal statements.

The local measures at four therefore give three different controls: the full-lattice mass and its valuation strata, the relative normalization at the same target, and agreement on the same small source box. None of the chart computations needs to cover the whole lattice for the all-depth tube proof to identify its total measure. The mass proof and the chart compatibility proof can consequently be checked independently against each other's choice of normalization.

\begin{itemize}
\item \href{https://github.com/nousentllc/riemann-hypothesis/tree/4be022986be0e29b4d38f9d04b17956131fe4d56/research/uriel/experiments/target-four-haar}{Original versus split target Haar at four}. The revised valuation evidence travels with this manuscript.
\item \href{https://github.com/nousentllc/riemann-hypothesis/tree/d69e65e6ac84b552fd7b0f112570904abe2ebdb1/research/uriel/experiments/target-four-regular-chart}{Predecessor chart and readable-field comparison}.
\item \href{https://github.com/nousentllc/riemann-hypothesis/tree/a4cdffe5be81baa134fc9c82219481e0070fc09c/research/uriel/experiments/target-four-chart-overlap}{Original two-pivot formal study and widened chart}.
\end{itemize}

\section{Consequences and comparison with prior work}
Let $M_k$ denote the regular mass on the square-unit classes. The excess $\varepsilon_k=M_k-2=2^{1-8k}$ is positive. To obtain $\varepsilon_k\le2^{-h}$, one needs $8k\ge h+1$. This changes the target. For a fixed $k$, increasing coefficient precision to $2k+1$ gives the exact stabilized count, even if the excess is smaller than the tolerance of a plotting routine. Convergence as the target approaches zero and stabilization as the scalar modulus is refined concern different variables.

With valuation normalized by $v(\pi)=1$, $s=4^ku^2$ satisfies $v(s)=4k$. If one uses $|\pi|=1/2$ for the module of additive Haar scaling, the excess is $2|s|^2$. The spectral absolute value extending the usual one on $\mathbb Q_2$ satisfies $|\pi|=2^{-1/2}$. In that convention the excess is $2|s|^4$. The expression $2^{1-2v(s)}$ avoids this ambiguity. No absolute-value convention is needed to evaluate the Lean theorem at any given $k$.

The lower bound $m_{[4^ku^2]}(L)\ge2$ requires no valuation cap for the square family. Its sharpness comes from arbitrarily large valuations in one square class. The companion mass in Equation~\eqref{eq:companion-mass} gives a positive value below that bound at a represented regular target, with the original lattice and scalar normalization fixed. The absent $\pi$ bin supplies a different example, namely failure of representation in the finite tests. Neither example determines the remaining local factors of a global product.

For the companion family the signed deviation is $-2^{1-2v(s)}$, where $v(s)=4k$ and $s=4^k(1+\pi)u^2$. The two families therefore approach the same limit from opposite sides. Their sharp finite cutoff describes resolution at fixed $s$. Their common limit describes variation of $s$. The finite cutoff and original named-place mass for each branch now have checked Lean endpoints.

\subsection{Representation and density}
O'Meara's dyadic classification of forms~\cite{omeara1953} identifies isometry data, which helps compare lattices. His integral representation result~\cite{omeara1958} treats the unramified dyadic base case. Beli~\cite{beli2022} proves a representation criterion for pairs of quadratic lattices over general dyadic local fields, including ramified fields. A representation criterion can settle whether a scalar is represented. Density measures how often the equation holds as its precision grows. Here both residual unit classes at valuation $4k$ are represented, and they have different densities and the same least stable depth.

\subsection{Four squares on the same ramified field}
Thompson's four-square calculation~\cite{thompson2024} is the closest comparison found in this review. Section~3.1 covers fields $\mathbb Q(\sqrt d)$ for $d\equiv2\pmod4$, including the $d=2$ case in Section~3.1.1. Its local factors use a finite primitive calculation and a sum of contributions from divided vectors. The residue field again has two elements. In four variables the tube denominator is $2^{3d}$ at uniformizer depth $d$ and the divisible part contracts by $(1/2)^4/(1/4)=1/4$ under one division by $\pi$. In six variables the denominator is $2^{5d}$ and the contraction is $1/16$. The field and Haar convention agree in this comparison. Changing the source rank changes the contraction. Our finite check at unit target one reproduces Thompson's depth-five count $2^{16}$, giving $2^{16}/2^{15}=2$ in four variables. The six-square calculation accounts separately for its own strata.
Hanke~\cite[Section~3]{hanke2004} provides the framework for separating local solutions by reduction type and deriving density recurrences. He and Yang~\cite{heyang2024} treat quadratic polynomials over non-dyadic fields and over dyadic fields unramified over $\mathbb Q_2$. The base in our example has ramification index two. Cho~\cite{cho2016} studies a ramified relative Hermitian extension over an unramified dyadic base. The group-scheme local density there enters a mass formula for a Hermitian lattice, whereas our density counts scalar representations.
The finite counting and descent belong to the established local-density tradition. This paper gives the precise six-variable shell law with least stable precision and a Lean-checked identification with the named lattice and normalized measure in the pinned formalization. The literature review establishes overlap in method and separates the inputs to each formula. Priority for the numerical density law remains open.
\section{Verification and reproducibility}
The endpoints for the main theorem are \code{UnitTransport.exact_range_at_exponent} and \code{UnitTransport.original}. The earlier square specialization is \code{RamDilate.original}. Its conclusion uses the original \code{hermScal} target and \code{latV} lattice at the named place. Its hypotheses supply an integer index with proof of positivity, an integral unit, normalized scalar Haar, and an admissible family. There is no extra counting, continuity, or field-isomorphism assumption in the theorem exposed to the reader. The following guide distinguishes similar-looking statements with different evidential roles.

\begin{description}[style=nextline]
\item[\code{RamDilate.contact_sixteen}] Computes a single integer from the inherited census by evaluation in the kernel. This is an independent route within that census to the finite test at sixteen. Removing it leaves the universal endpoint derivable.
\item[\code{RamDilate.imprim_double_nat}] Counts lifts through division by $\pi$. One free bit per coordinate contributes the factor $64$. Its stronger parent lemma permits arbitrary targets in the doubled coefficient quotient.
\item[\code{RamDilate.primitive_multiple}] Counts the complementary stratum at every sufficiently fine coefficient depth. Equal cardinalities follow from a permutation on unit roots and a first-unit choice on the vector. The base count at the zero residue in the finite ring enters here.
\item[\code{RamDilate.powers} and \code{RamDilate.counts}] Solve the recurrence for every integral exponent $e\ge2$ of two and specialize it to the square-dilate family. The cleared integer identity records the precision as a function of the target index.
\item[\code{RamDilate.last_shortfall}] Produces a strict counterexample to any earlier stabilization threshold in the coefficient tower by computing the precise zero-bin count. It treats each $k$ symbolically.
\item[\code{RamDilate.companion_pair} and \code{RamDilate.OddCell.last_odd}] Add the two named child counts and identify the actual congruence with their disjoint union. The minus law has the single precision specified in its type. The companion's immediate Haar tube is evaluated in \code{OddCell.last_odd_haar}.
\item[Every uniformizer depth on the square branch] \code{RamDilate.StableOdd.sharp_stabilization} characterizes the least permanently stable precision for the actual scalar ideal balls. It uses the intermediate nonsquare comparison, the deep unit-square orbit and positivity of the target ball. This sharpness theorem complements the mass calculation. It has its own standalone kernel and axiom receipt.
\item[\code{DilateTransport.original}] Converts a cofinal-count hypothesis to the original mass for every integral unit. It is conditional in this module. The unconditional \code{RamDilate.original} supplies the counts. Reading only the former could leave the impression that the finite premise remained outstanding.
\item[\code{RamDilate.Companion.no_companion_unit}] Checks the reduction modulo two that excludes six coordinates divisible by two at the resolved companion target. The count at the first resolved bin comes from the earlier module. The remaining proof of the companion's tail and original mass is given in Section~\ref{sec:companion-fiber}.
\item[\code{RamDilate.realized}] Selects a family satisfying all targets simultaneously. The Lean term reuses the earlier target-four existence theorem and discards its old mass conjunct. As a result its syntactic dependencies include the earlier equality even where only the witnesses are used.
\end{description}

\subsection{Testing the proof's dependencies}
The audit starts with each named declaration and follows constants in its elaborated type and value inside project and study modules. It counts 938 declarations for the universal mass, 997 for the existence statement, 83 for the target-sixteen contact computation, and 314 for the strict coefficient cutoff. These figures describe reachable constants under the explicit module filter. They provide neither line coverage nor fractions of the RH repository.

The universal mass reaches the primitive permutation, primitive and divisible counts, base census, original trace Gram matrix, actual integral subring comparison, cylinder theorem and original regular-fiber ratio theorem. The contact lookup at sixteen and the strict cutoff theorem are absent from this closure, by design. The cutoff proof can reach facts about the same finite strata without passing through the measure correspondence. Verifying these inclusions and exclusions tests the direction in which reasoning actually ran. Separate theorem names or diagrams by themselves would not establish those facts.

As a negative control we altered the raw count at sixteen by exactly one while retaining the target and the same certified census. The Lean test must reach the altered equality and reject it as false. A missing import or a different elaboration failure is classified as an inconclusive control. An earlier perturbation at four remains in the full replay. No alteration of the original pinned sources is needed for either test.

\subsection{The trust boundary}
The complete study inventory covers 120 local modules. The arbitrary-unit edition extended the 114-module companion replay by six modules for the residue classification and transport. Lean 4.33.1 elaborates these sources and the standalone kernel checker then checks each module. We compare the SHA-256 of each of the 1,038 original dependency objects and the Git blob identity of its corresponding pinned source. The separate selected-import replay considered 29,137 declaration records over the compiled Mathlib base, accepted and located 29,109, and skipped 28 unsafe or partial records. It reports 239 shared declaration names. These numbers count different things from the study module inventory. The original source revision is \code{40e56bab}; the Mathlib revision is \code{0df444a3}. Both full hashes and the compiler identifier are recorded in the release.

The queried endpoint axiom reports contain \code{propext}, \code{Classical.choice} and \code{Quot.sound}. In particular a numerical oracle for local densities is unnecessary. The term selecting a finite permutation uses classical existence and the original analytic construction supplies a family whose existence is sufficient. The numerical code computes explicit finite counts for requested addresses. It does not compute a code representation for the full measure family or extract the classically chosen unit roots.

The replay covers the arbitrary-unit extension under the pinned environment, including the full residue partition, sharp cutoff, shell identification and original-measure range. The selected original imports sit over prebuilt Lean and Mathlib dependencies. The experiment does not rebuild the entire RH archive from source. A person validating what was proved should check the literal statement, the normalization and the correspondence with the paper as well as the kernel status. A type-correct theorem about another lattice or normalization could pass the same checker.

\subsection{Reproducing the release}
The release records the original dependencies by path and hash. The upstream source and compiled dependencies are obtained separately. The manuscript and original documentation are released under CC BY 4.0 and the original study software under the MIT License. The accompanying component notice identifies the scope of each license.
The ZIP provides one editable LuaLaTeX source, its PDF, all 120 study modules, the independent all-address control and its exact output, and the replay and build receipts. The source embeds the original Nous PNG. Build it three times with LuaLaTeX to settle cross-references and the table of contents.

Run \code{python3 verify.py} from the extracted ZIP to regenerate the finite controls and match the source and manuscript hashes against their receipts. The formal replay command in the accompanying README uses the pinned Lean SDK, built Mathlib, original dependency objects and original source tree. From an empty working directory the script elaborates each study module, invokes the standalone kernel checker on its object, and records the axioms at the requested declarations. Reproducing the separate selected-original-import declaration audit is an additional step described in the square-dilate release.

\appendix
\section{Finite checks by target and by solution stratum}
The experiments here use integers throughout. Each number has a specified scalar quotient and denominator. A control tests its own finite prediction. Quantification over later depths comes from the lifting argument.
\subsection{Whole shells and a nonsquare control}
The independent convolution constructs a histogram of single squares on each tested quotient and convolves it six times. It visits every visible target bin on the shell, rather than just the two chosen representatives. At $d\geq4k+2$ there are $2^{d-4k-1}$ such bins, divided equally between the two coefficient parities. These are finite diagnostics. The all-depth comparisons and original-measure theorem above are proved independently of the Python implementation.

\begin{center}
\begin{tabular}{@{}r r r l l@{}}
\toprule
$k$ & $d$ & Bins per class & Even coefficient & Odd coefficient \\
\midrule
1 & 6  & 1  & $257/128$ & $255/128$ \\
1 & 10 & 16 & $257/128$ & $255/128$ \\
2 & 10 & 1  & $65537/32768$ & $65535/32768$ \\
2 & 12 & 4  & $65537/32768$ & $65535/32768$ \\
3 & 14 & 1  & $16777217/8388608$ & $16777215/8388608$ \\
\bottomrule
\end{tabular}
\end{center}
The experiment also checks that the single unresolved bin at depths $5,9,13$ has ratio two. It independently enumerates the unit squares modulo four and tests the positive nonsquare center $(4,8)$ at depth ten. The cutoff proof handles every intermediate odd depth by the two-child argument, where sampling the central child alone would miss the main dependency.

\subsection{Target sixteen and its first stable digits}
There are two notions of depth. In the tables, $d$ counts uniformizer digits. In the main Lean count, $r$ counts binary digits in \emph{each} of the two coefficients $a,b$ of $a+b\pi$. The latter ring is
\[
 R_r=\mathcal O/(2^r)=\mathcal O/(\pi^{2r}), \qquad q_r=|R_r|=2^{2r}.
\]
Thus $r=5$ means $d=10$. For a uniformizer depth $d$ of either parity, the two coefficient moduli are $2^{\lceil d/2\rceil}$ and $2^{\lfloor d/2\rfloor}$. Prescribing six coordinates and one scalar equation leads to the density denominator $2^{5d}$. An ordinary probability would use $2^{6d}$.

\begin{center}\small\begin{tabular}{rrrrr}\toprule
$d$ & Raw count at 16 & Primitive density & All-divisible density & Total\\\midrule
8 & $2^{41}$ & $15/8$ & $1/8$ & $2$\\
9 & $2^{46}$ & $15/8$ & $1/8$ & $2$\\
10 & $65537\cdot2^{35}$ & $15/8$ & $4097/32768$ & $65537/32768$\\\bottomrule
\end{tabular}\end{center}
At $d=8$ the scalar sixteen is zero in the quotient. At $d=9$ it is distinguishable from zero, but the measured density is still two. Reading this as an exact mass would miss the first nonzero correction. The integer $65537\cdot2^{35}=2{,}251{,}834{,}173{,}423{,}616$ comes directly from a Lean-certified finite census. The final measure identity has a separate proof that works without using this target-sixteen lookup. The two routes share the underlying census at modulus $32$, so agreement between them checks the specialization and recurrence without providing an independent formal foundation.

For a hand check that does not require enumerating even this finite ring, use the established $D(4)=257/128$. A single division gives
\[
 D(8)=\tfrac{15}{8}+\tfrac1{16}\tfrac{257}{128}
      =\tfrac{4097}{2048},\qquad
 D(16)=\tfrac{15}{8}+\tfrac1{16}\tfrac{4097}{2048}
      =\tfrac{65537}{32768}.
\]
The fraction $4097/32768$ in the table is the entire divisible contribution at sixteen. The excess over two is only $1/32768$. Subtracting the constant part of the divisible contribution gives exactly that excess. Confusing the whole stratum with its excess would obscure why the result stays near two even as the excess decays.

\subsection{Where the solutions at sixteen actually lie}
The recurrence splits off all vectors with at least one unit. After dividing the remainder by $\pi$, the same split can be made again. This gives a finer question than the total mass. On the resolving quotient at sixteen, how much of the count comes from vectors whose six coordinates share exactly $j$ powers of $\pi$? The following independent exact experiment answers it without choosing a unit index.

Let $T_j$ be the number of solutions at $16$ modulo $\pi^{10}$ for which every coordinate lies in $\pi^j\mathcal O$. The number with exact common power $j$ is $T_j-T_{j+1}$. In terms of $a+b\pi$ the input restriction is
\[
  2^{\lceil j/2\rceil}\mid a,\qquad
  2^{\lfloor j/2\rfloor}\mid b .
\]
This follows directly from $\pi^{2l}=2^l$ and $\pi^{2l+1}=2^l\pi$. For odd $j$ it is the real coefficient that pays the extra factor of two, since multiplication by $\pi$ sends $(a,b)$ to $(2b,a)$. The finite experiment forms the restricted one-square histograms anew and performs the sixth convolution at each level $j$. Subtracting two cumulative integers whose inputs are nested cannot produce a negative stratum. Their successive differences must add back to the target-sixteen count.

\begin{center}\small\begin{tabular}{rlll}\toprule
$j$&Density $(T_j-T_{j+1})/2^{50}$&Contribution in units of $1/32768$&Reduced target\\\midrule
0&$15/8$&61,440&16\\
1&$15/128$&3,840&8\\
2&$15/2048$&240&4\\
3&$1/2048$&16&2\\
4&$1/32768$&1&1\\\bottomrule
\end{tabular}\end{center}
The reduced target in the last column is the one reached after dividing all coordinates by the common power. At level five there are no vectors left. If all coordinates were divisible by $\pi^5$, every square would be zero modulo $\pi^{10}$, while sixteen is the nonzero class $\pi^8$. The numerators in the third column sum to $65{,}537$. Multiplying by $2^{35}$ recovers the raw count. The first stratum alone accounts for $61{,}440/65{,}537$ of all solutions in this finite fiber. This is a conditional proportion of solutions at one scalar; $15/8$ in the second column is a density relative to scalar Haar. It can exceed one while the conditional proportion cannot.

At this precision the four outer strata contribute exactly $65{,}536/32{,}768=2$, and the deepest nonempty stratum adds $1/32{,}768$. Attributing the numerical excess entirely to this stratum is a valid additive decomposition for sixteen. It says something more precise than attributing the excess to a character order, because it identifies an actual subset of vectors. The character expansion answers a different question about oscillations among scalar bins. Scripts can agree on the total while assigning different meanings to their summands. The five-stratum table is an independently executed finite computation. The formal endpoint uses the exact two-stratum recurrence rather than depending on this table.

\subsection{Checks on precision, invariance, and existence}
Three common shortcuts give falsifiable predictions here. The first is to suppose that the count stabilizes as soon as a center is nonzero in the scalar quotient. A center of valuation $4k$ becomes distinguishable from the zero residue at $d=4k+1$. The two-child calculation disproves the shortcut for every $k\ge1$. The distinction matters to a practical run. At depth 17 the center 256 already has a distinct address. Its parent density is still exactly two. One additional digit changes it to $4294967297/2147483648$.

The second shortcut is to suppose that if two scalar bins give the same answer then an integral scalar change of variables can identify them. The equal counts for $1+2\pi$ at the specified precision survive a test in which the required scalar square root already fails to exist modulo four. Primitivity, which controls an additive displacement by editing one coordinate, can equate counts in places where scaling the entire vector cannot. This helps explain why the proof needs both an additive pivot permutation and multiplicative unit invariance. They act on different sets and preserve different pieces of information.

The third shortcut is to prove the equality for a convenient family of measures and then silently extend it to all disintegrations. In a nondiscrete scalar space, changing a family at one scalar can leave every integral over scalar space unchanged. The original regularity estimate is precisely what prevents this change from surviving at the nonzero scalar in the class of admissible families used here. Recomputing more residue classes cannot strengthen an almost-everywhere conclusion to one about a chosen scalar. Even a perfectly computable count for every residue would leave pointwise uniqueness unproved without the regularity input.

The logical dependence can be tested by removing individual ingredients. Discard the explicit local-place comparison and the calculation remains a theorem over $\mathbb Q_2(\sqrt2)$ in chosen coordinates, but the original coordinate lattice is no longer identified. Discard unit lifting from the original valuation ring and only the scalar one-unit representative is supplied to the model proof. Discard the all-divisible recursion and the certified finite bin at sixteen still returns an integer, but it gives no law as $k$ varies. Discard the independent numerical tests and the formal proofs remain valid; discrepancies between an implementation of the formula and the formal statement become harder to diagnose. The artifacts preserve these distinctions so that reproducing one of the four checks cannot be misreported as reproducing the others.
\subsection{Four grandchildren of a zero bin}
At sixteen one can draw the address tree without choosing any coordinates of a source vector. At depth eight, both scalar coefficients are read modulo sixteen. The target is the zero pair at this precision. Depth nine adds a bit to the real coefficient, making the two possibilities $(0,0)$ and $(16,0)$ with coefficient moduli $32,16$. Depth ten adds the missing bit to the $\pi$ coefficient. There are then four possible scalar addresses over the original parent. The certified census at modulus 32 distinguishes all four.

\begin{center}\small
\begin{tabular}{@{}lllr@{}}\toprule
Depth-eight parent&Depth-nine child&Depth-ten child&Density at depth ten\\\midrule
$(0,0)$&real high bit $0$&$(0,0)$&$2$\\
&real high bit $0$&$(0,16)$&$2$\\[2pt]
&real high bit $1$&$(16,0)$&$2+1/32768$\\
&real high bit $1$&$(16,16)$&$2-1/32768$\\\bottomrule
\end{tabular}
\end{center}
Their common scalar volume is $2^{-10}$. Multiplying each line by this factor converts its density into product Haar mass in the corresponding source tube. The two grandchildren below the real-high-bit-one child together therefore have source mass $4/1024=1/256$. Their scalar parent has volume $1/512$, giving ratio two. The other two grandchildren give exactly the same parent ratio by a different mechanism: their individual deviations vanish. At depth eight the whole source tube has mass $8/1024=1/128$ over a target of volume $1/256$. All three levels agree on the integrated mass once the relevant target sets agree.

The check also gives an example of how a mistaken argument can pass several validations. Exchanging the two signs in the last column preserves both parent masses, the grandparent mass, the global histogram of multiplicities, and the set of positive scalar classes. It changes the mass on the stated square branch. The certificate evaluates the named scalar address rather than merely checking a distribution of counts. The independent Fourier calculation recovers the same entries by evaluating the inverse transform at their separate coordinates. A check which recorded only the averages would be intrinsically unable to see this error.

One can also test the conditional proportion of source tuples. At depth ten the probability that a uniformly drawn integral vector reduces to one representing sixteen is
\[
      \frac{65537\cdot2^{35}}{2^{60}}=\frac{65537}{2^{25}}.
\]
Multiplying by the inverse scalar-cell volume $1024$ gives $65537/32768$. By contrast, conditional on being in the depth-nine tube at sixteen, the probability of landing in the positive child is
\[
     \frac{65537/2^{25}}{1/256}=\frac{65537}{131072}.
\]
The excess above one half is $1/131072$. This is another expression of the measured imbalance. It quantifies the deviation in a conditional probability on source tuples, whereas $1/32768$ quantifies the deviation in a normalized fiber density. Converting between the two uses the volumes of the particular parent and children. These numbers cannot be interchanged when assessing numerical detectability.

\subsubsection{What an ordinary sample would miss}
For independent draws conditional on the depth-nine tube, the positive-child indicator has nearly Bernoulli variance $1/4$. In a hypothetical sample of $N$ such draws its empirical fraction would have standard deviation close to $1/(2\sqrt N)$. Making that comparable to the deviation $2^{-17}$ requires $N$ of order $2^{32}$ conditional draws. An unconditional rejection sampler would additionally encounter the conditioning event with probability only $1/256$. These are design calculations for a hypothetical sampling experiment. No statistical runs, random seeds or confidence intervals enter the exact census. The calculation explains why the choice of exhaustive modular counts has mathematical consequences even for this fairly small target.

\subsection{Why the determinant and the dimension both matter}
The arithmetic factor $1/16$ can be reconstructed from the dimension six and the quadratic degree, but neither one alone is enough. Suppose a homogeneous quadratic map on $h$ local scalar coordinates has one scalar target and scalar residue field of size two. Multiplication by $\pi$ on all source coordinates changes product Haar by $2^{-h}$. Multiplication by $\pi^2$ on the target changes scalar Haar by $2^{-2}$. For the all-divisible stratum this predicts a density transfer of $2^{2-h}$. At $h=6$ this gives $1/16$. Changing rank changes the exponent and can also change the primitive contact value, so even the fixed point will generally change. This is a written scaling calculation under its stated one-target and homogeneity assumptions.

In the present finite model the target is an element of a quadratic coefficient ring. Its two ordinary coefficients define two equations over $\mathbb Z/2^r$. Counting six \emph{pairs} as six ordinary scalar variables would discard half of the coordinates in both the numerator and the target normalization. The cardinality of the local scalar quotient is $q=2^{2r}$, so the total number of inputs is $q^6=2^{12r}$. Prescribing the two coefficients of the target accounts for a volume factor of $q^{-1}$ in the local scalar convention. Dividing a raw integer count by $2^{6r}$ or by $2^{5r}$ silently changes the units of the calculation. The final density denominator is $q^5=2^{10r}$.

For a global application the lattice coordinates introduce an additional possible factor. The trace Gram matrix in basis $1,i$ is $2I$. The scalar coordinate on a one-by-one Hermitian target uses half the trace. The two factors compensate in the coordinate expression for $Q$. Multiplying the polynomial by two a second time would move the target to a neighboring valuation class; it would not merely rescale the displayed answer by two. At the resolving threshold such a shift also changes the digit at which one first sees an excess. This is why verification of the polynomial identity, the scalar measure, and the actual integral lattice are all needed in the same argument.

The distinction between exact finite and pointwise statements persists even when the exact normalization is known. The first resolved companion bin fixes the sign and magnitude of the correction there. The original mass is identified only after the fixed-target lift and the regular-fiber comparison in Section~\ref{sec:companion-fiber}. A diagonal of finite counts with both scale and depth changing supplies no cofinal statement for any one target.

\section{Finite anchors and independent verification}\subsection{A group algebra calculation at depth five}
At depth five write $X^8=Y^4=1$ in the integral group algebra of the additive residue group. A monomial $X^aY^b$ records the target $a+b\pi$. Define $B$ to be the histogram of squares of all $a+b\pi$ with $a$ even, and $A$ the histogram of squares of all elements. Then
\[
 B=4(1+X^2+X^4+X^6),\qquad A=B+8X+8X^3Y^2.
\]
For $a$ even the linear coefficient $2ab$ vanishes modulo four. Checking $b$ even or odd gives the four displayed even constant terms with multiplicity four. For $a$ odd the constant term of $a^2$ is one modulo eight. Even $b$ produces $X$, while odd $b$ produces $X^3Y^2$. There are eight origins of each. The sum of coefficients is 16 for $B$ and 32 for $A$.
\par
The primitive histogram is $A^6-B^6$. This difference counts all tuples with at least one unit without choosing a pivot or overcounting the tuples with several unit positions. One can reproduce the small target table with ordinary binomial coefficients. Here is the calculation for the $X^4$ coefficient. Write $S=1+X^2+X^4+X^6$; then $S^j=4^{j-1}S$ for $j\ge1$. Choose $k$ of the six positions from $A-B$. For $k<6$, $(A-B)^k=8^kX^k(1+X^2Y^2)^k$. To contribute at $X^4Y^0$, $k$ must be even. With $k>0$ there are $2^{k-1}$ ways, counted with binomial multiplicity, to select an even number of $Y^2$ terms. Each such term is spread uniformly over the four even $X$ powers by the remaining $B$ factors.
\par
For $k=2$ the contribution is $\binom62 8^2\,2\,4^{7}=31{,}457{,}280$. Here $4^7$ combines $4^4$ from the four factors of $B$ with $4^3$ from $S^4$. For $k=4$ the contribution is $\binom64 8^4\,8\,4^3=31{,}457{,}280$. For $k=6$ the condition $6+2j\equiv4\pmod8$ forces $j$ odd, whereas $Y^{2j}=1$ forces $j$ even. That term vanishes. Thus the primitive numerator is $62{,}914{,}560$, producing $15/8$ after division by $32^5$. The $k=0$ part is $4^{11}=4{,}194{,}304$; adding it gives $67{,}108{,}864$ and total density $2$ at this depth.
\par
This arithmetic offers a diagnostic for the code: a restriction that keeps only vectors with exactly one unit would give zero at this target. The primitive contribution comes from two or four unit positions in this five-digit calculation. Primitivity is existential across coordinates, and the difference of the two full convolutions implements that existential condition exactly.
\begin{center}\small\begin{tabular}{lrrr}\toprule
Target modulo $\pi^5$&All six-tuples&All divisible&Primitive density\\\midrule
$0$ &67,108,864&4,194,304&$15/8$\\
$1$ &67,108,864&0&$2$\\
$2$ &71,303,168&4,194,304&$2$\\
$4$ &67,108,864&4,194,304&$15/8$\\
$2\pi$ &66,060,288&0&$63/32$\\
$4+2\pi$ &68,157,440&0&$65/32$\\\bottomrule
\end{tabular}\end{center}
The table uses ordered vectors. Multiplicities of residue representatives are essential. Counting the two odd square values once each would divide the primitive contributions by large, dimension-dependent factors. The independent binary-digit computation uses carries from digit $j$ into $j+2$, where the usual binary algorithm would carry into $j+1$. Its agreement tests precisely the relation $2=\pi^2$ in the enumeration.
\subsection{Why one finite census controls every fine cell}
The computational representation of a cofinal quotient is
\[
 S_k=(\mathbb Z/(32\cdot2^k)) [\pi]/(\pi^2-2),\qquad S_0=\mathcal O/32\mathcal O.
\]
Here $k$ counts extra \emph{rational} binary digits in each coefficient. The kernel of $S_k\to S_0$ has $h=(2^k)^2$ elements. Each coefficient independently has $2^k$ lifts, even if the target vector has many zero entries. A tuple of six coarse entries therefore has $h^6$ lifts.
\par
Fix any scalar $b$ reducing to four in $S_0$. Coefficientwise division of ordinary representatives by $32$ displays $b=4+32w$. The calculation does not divide $b-4$ inside the quotient by a zero divisor. The representative division produces one valid lift $w$, and a different valid lift gives the same $b$. Use the five-digit result at the unit $u=1$ and desired increment $\pi w$. It gives $y$ with
\[
 (1+\pi^3y)^2=1+\pi^5(\pi w)=1+8w.
\]
The scalar $v=1+\pi^3y$ is a unit. Hence $4v^2=4+32w=b$. Multiplication by $v$ on all six source coordinates gives a bijection between solutions at four and solutions at $b$ at the same fine depth. In particular it respects the all-divisible stratum. The existence of one unit for each target suffices. A single unit working for all targets would contradict the purpose of the construction.
\par
Count the set of fine vectors for which $Q(x)$ reduces to four in two ways. First choose a coarse solution and then six independent scalar lifts. This gives $N_0(4)h^6$. Alternatively choose a fine target over four and a vector above it. There are $h$ targets and all corresponding counts are $N_k(4)$ by the unit action. Thus
\[
         hN_k(4)=h^6N_0(4),\qquad N_k(4)=h^5 N_0(4).
\]
Since $h>0$, cancellation in the natural numbers is legitimate. The exponent five is the difference between six independently lifted inputs and one lifted scalar output. Both cardinalities are over the ramified ring. Treating $2^k$ as the size of the target lift set would miss the second coefficient and give a false growth law.
\subsubsection{A worked transition beyond the base}
The first base ring has $1024$ elements. The next one has $4096$, so $h=4$. The base solution count therefore scales by $4^5=1024$. The source cells themselves shrink by $4^6=4096$ and the target cell shrinks by four. The ratio remains $257/128$. This computation makes the gain in the raw integer numerator compatible with the loss in absolute source probability. Multiplying by $4^6$ instead would predict constant absolute source volume in every smaller target, contradicting additivity across the four target children.
\par
The mechanism applies to other homogeneous quadratic maps over the same quotients. A unit-square orbit already forces equal counts of all fibers inside that orbit. To use it on a whole neighborhood, one still needs the orbit to contain every lift and an anchor for the coarse mass. For this target, $4$ has uniformizer valuation four and a unit square can be prescribed five digits later. The formal proof takes the even level ten; the corresponding written orbit containment already works for increments in $\pi^9\mathcal O$. Choosing the even level trades one digit of precision for two equal coefficient moduli and a simpler certified count. It does not identify nine as the minimal threshold for local constancy of the total density.
\subsection{Certifying counts from a space of $2^{60}$ tuples}
The source ring $S_0$ has 1024 elements. Six independent entries yield $1024^6=2^{60}$ vectors. Iterating through that list would be an especially poor match for a proof checker. The arithmetic certificate uses the exact count of ordered tuples with a specified square sum. Write it as $C_d(t)$ for $d$ coordinates. Deleting the first coordinate gives a bijection with the disjoint union indexed by its possible values $z$. Thus
\[
 C_0(t)={\bf1}_{t=0},\qquad C_{d+1}(t)=\sum_{z\in S_0}C_d(t-z^2).
\]
This recursion is a theorem about cardinalities of subtypes. Its implementation must therefore realize the same subtraction in the ring as in the integer computation.
\par
The address of $a+b\pi$ is $32a+b$ with $0\leq a,b<32$. The certificate verifies that decoding an address after encoding the residue recovers the same residue. The lookup for $t-z^2$ subtracts the two square coefficients after adding $4096$, a multiple of $32$. This addresses a subtle implementation failure: subtraction in the natural numbers truncates at zero. The largest constant coefficient subtracted is $31^2+2\cdot31^2=2883$, and the largest linear coefficient is $2\cdot31^2=1922$. The offset dominates both before taking residues. Using a smaller unverified offset could turn some negative arguments into zero and systematically bias the census.
\par
A unit $v$ permutes source vectors by scalar multiplication. It takes the target $t$ to $v^2t$. The finite certificate supplies representatives for 58 classes, records a unit witnessing a route from each of the 1024 addresses to its representative, and checks the units and their inverses. For the counting theorem it would suffice to give a valid covering by representatives; minimality of the representative set is unnecessary. The program generating the certificate groups the actual square-unit orbits. Soundness of an individual equality uses its witnessed unit.
\par
The certificate gives one row of counts per dimension on these representatives. At each of six transitions, Lean checks that summing the previous row with the ring offsets produces the proposed next row at every representative. If the generator supplied a wrong digit, proving the corresponding finite Boolean equality in the kernel would fail. If all transitions pass but the lookup represents another polynomial, the comparison with the original subtype cardinality would fail. Both obligations occur in the proof. The calculation uses ordinary kernel reduction; no native computation oracle is an axiom of the theorem.
\subsubsection{From one address to a fraction}
Looking up the address $(4,0)$ in the row for six variables gives
\[
 C_6(4)=2{,}260{,}595{,}906{,}707{,}456=257\cdot2^{43}.
\]
The denominator for the normalized count is $1024^5=2^{50}$. Cancelling gives $257/128$. For the absolute source probability the denominator is $1024^6=2^{60}$, which gives $257/131072$. These two divisions answer different questions. Both can be checked without any floating-point conversion and without constructing any individual tuple in the fiber.
\par
The finite check also illustrates how a formal table differs from a list of computed outputs. The full-table theorem quantifies over every $t\in S_0$, and the recursion proves the row from the previous dimension. In particular the target-four theorem can be read as a corollary of a reusable finite census. The analytic theorem, by contrast, uses only one coarse count and the unit-square action on its neighborhood. Extending every coarse bin to an original fiber measure would require additional regularity and control specific to that target. The value at a singular target is a particularly important exception.
\subsection{Independent spectral accounting}
There is a way to recover the numerator without following the dimension recursion or its orbit representatives. Treat the additive group as $G=(\mathbb Z/32)^2$, choose a primitive thirty-second root of unity $\zeta$, and use its characters
\[
     \chi_{u,v}(a,b)=\zeta^{ua+vb},\qquad u,v\in\mathbb Z/32 .
\]
The characters are indexed by the coordinates of the \emph{additive} group. No assumption about a perfect trace pairing on the ramified integer ring is involved. For each character compute the one-variable quadratic sum
\[
 g(u,v)=\sum_{a,b\bmod32}\zeta^{u(a^2+2b^2)+v(2ab)} .
\]
Independence of the six coordinates gives $g(u,v)^6$. Orthogonality of characters isolates the target $s=(c,d)$:
\[
 N(s)=\frac1{1024}\sum_{u,v\bmod32}\zeta^{-uc-vd}g(u,v)^6.
\]
For completeness, the sum of $\zeta^{un}$ over $u$ is $32$ when $n=0$ modulo $32$ and zero otherwise, by the finite geometric series. Applying this identity separately to both coordinates leaves exactly the tuples at $s$. After normalizing by $1024^5$, the overall denominator in the character sum becomes $1024^6$. This explains the normalization of every entry in the table below.
\par
The implementation works in $\mathbb Z[X]/(X^{16}+1)$ throughout. A term of degree $16+j$ contributes the negative of its coefficient to degree $j$. Each $g^6$ and the target phase are multiplied in this ring using integer arithmetic. Summing the characters of a given additive order leaves only a constant coefficient in each case reported. The other fifteen coefficients are checked against zero. This tests arithmetic cancellation that a numerical evaluation of a complex exponential could merely approximate.
\begin{center}\small\begin{tabular}{lrrrrrrr}\toprule
Target&1&2&4&8&16&32&Total\\\midrule
$4$&1&1&0&$1/128$&0&0&$257/128$\\
$2$&1&1&$1/8$&0&0&0&$17/8$\\
$1$&1&1&0&0&0&0&$2$\\
$\pi$&1&$-1$&0&0&0&0&$0$\\
$1+\pi$&1&$-1$&0&0&0&0&$0$\\
$2\pi$&1&1&0&$-1/32$&0&0&$63/32$\\
$4+2\pi$&1&1&0&$1/32$&0&0&$65/32$\\
$16$&1&1&0&0&0&$1/32768$&$65537/32768$\\\bottomrule
\end{tabular}\end{center}
Column labels are additive character orders. A zero means net cancellation over the whole order. The numerical check makes no claim that every single summand in such a column vanishes.
\subsubsection{Why the first two columns dominate}
For every integral square the coefficient of $\pi$ is $2ab$, an even number. The character $(-1)^b$ on the target is therefore identically one on every represented source value. Its Fourier term adds one unit at a target with even linear coefficient and subtracts one at a target with odd linear coefficient. The trivial character contributes one everywhere. At four this explains the baseline of two as the concentration of mass on a subgroup of index two. At $1+\pi$ the two terms instead cancel. The finer $1/128$ at four measures imbalance inside that subgroup. This is information the headline fraction by itself conceals.
\par
Order eight already distinguishes $(4,0)$ from zero in the first coordinate modulo eight. Order eight can also distinguish the two targets with linear coefficient two that split above depth four. Their correction has opposite signs. At sixteen no correction appears until order thirty-two. Thus the first precision at which a secondary term is visible depends on the specific target. Calling one universal number of digits sufficient to see all total-density corrections would confuse the primitive theorem with changes caused by repeated divisibility.
\subsubsection{What the two decompositions have in common}
At four the spatial split gives $240/128+16/128+1/128$. The spectral split gives $1+1+1/128$. Their common final increment invites a stronger interpretation. One can test it by restricting the one-coordinate Gauss sum to even $a$ before taking the sixth power. For the all-divisible six-tuples the order contributions at four are
\[
 1/64,\quad 3/64,\quad 1/16,\quad 1/128,\quad0,\quad0 .
\]
They sum to $17/128$. The $1/128$ contribution from order eight indeed survives entirely in the all-divisible part at this target. But its primitive complement has signed contributions at earlier orders; the spatial and spectral decompositions do not agree term for term. For example the primitive contribution at order four is $-1/16$, exactly offsetting the $1/16$ just displayed. A Fourier summand is a signed average, whereas disjoint spatial strata carry nonnegative measures. This comparison locates a genuine equality and a tempting false extension of it.
\subsection{An order-eight calculation by hand}
The independent Fourier computation can itself be challenged. An implementation error in cyclotomic multiplication might leave the final rational coefficient unchanged by accident. The small correction at four has a short hand derivation using only sums at modulus eight. It provides a check on phase, multiplicity, and the sign in the inverse transform.
\par
Put $\xi=e^{2\pi i/8}$ and let $(u,v)$ range over pairs modulo eight with at least one odd entry. These are exactly the characters of additive order eight on the eight-by-eight quotient. Viewed as characters on the 32-by-32 ring, every residue of each source coordinate modulo eight occurs equally often. The normalized one-variable sum is therefore $G(u,v)/64$ where
\[
 G(u,v)=\sum_{a,b\bmod8}\xi^{u(a^2+2b^2)+2vab}.
\]
At $s=4$ the inverse phase is $\xi^{-4u}=(-1)^u$. A character contributes $(-1)^u(G/64)^6$ to the normalized count. There are $8^2-4^2=48$ such characters.
\subsubsection{Sixteen characters with even first index}
Write $u=2c$ and take $v$ odd. The phase depends only on $a,b$ modulo four, so the original sum is four times
\[
    \sum_{a,b\bmod4} i^{c a^2+2c b^2+vab}.
\]
Since $2c b^2\equiv2c b\pmod4$, the sum over $b$ vanishes unless $2c+va\equiv0\pmod4$. Exactly one $a$ satisfies this condition. It is even, for which $ca^2\equiv0\pmod4$. We obtain $G=4\cdot4=16$ for all sixteen pairs. Each has positive target phase and contributes $4^{-6}$. For $(u,v)=(0,1)$ this can also be seen immediately from orthogonality: the inner sum over $b$ vanishes unless $4\mid a$, and there are two such $a$.
\subsubsection{Sixteen characters with two odd indices}
For odd $u$ one has $u^{-1}=u\pmod8$. Make the invertible substitution $a'=a+u^{-1}vb$. The form in the exponent becomes $u(a')^2+(2u-u^{-1}v^2)b^2$. If $v$ is odd, $v^2=1\pmod8$, leaving the same odd coefficient $u$ in both squares. The one-dimensional sum $g(u)=\sum_{a\bmod8}\xi^{ua^2}$ equals $4\xi^u$. Indeed the four odd arguments square to one, the two multiples of four square to zero, and the two remaining even arguments square to four, cancelling the multiples of four.
\par
It follows that $G=g(u)^2=16 i^u$. For each of these sixteen characters the sixth power of $i^u$ is $-1$. The inverse target phase is also $-1$. The two signs cancel and give another sixteen terms of $4^{-6}$. Failing to conjugate the target character may be invisible at the real phase $(-1)^u$; failing to use the target phase at all would cancel the entire contribution of the first group.
\subsubsection{Sixteen remaining characters}
Now $u$ is odd and $v$ even. The second coefficient after completing the square is $2u$ for $v\equiv0\pmod4$ and $-2u$ for $v\equiv2\pmod4$. Directly, $g(2u)=4(1+i^u)$ and $g(-2u)=4(1+i^{-u})$. Thus $G=16\xi^u(1+i^{\pm u})$. As $(u,v)$ varies, half these values are real with magnitude $16\sqrt2$ and half purely imaginary with that magnitude. For example $(1,0)$ gives $16i\sqrt2$, while $(1,2)$ gives $16\sqrt2$. To check the balance for any fixed odd $u$, the two phases differ by an odd power of $i$, and the two residue conditions on $v$ each have two representatives. Their sixth powers cancel in pairs after multiplication by the common target phase.
\par
The total contribution from order eight is therefore
\[
        16\cdot4^{-6}+16\cdot4^{-6}+0=\frac{32}{4096}=\frac1{128}.
\]
This also gives a concrete meaning to zero \emph{net} contribution. Sixteen nonzero order-eight terms sum to zero among themselves. Eliminating the whole character order or dropping all terms with $v$ even would generally be a different operation. The independent script checks the analogous cancellations at orders sixteen and thirty-two by exact arithmetic in the cyclotomic basis.

\clearpage\section*{Human and AI collaboration}
Justin Candler directed the research, selected the proof questions and controls, and commissioned and guided this consolidation. Uriel, an AI research assistant, and three AI proof workers developed and verified the first edition's square-family proof. Uriel developed the companion proof, including the coefficient-cylinder lift, sharpness theorem and named-place measure transport, executed the replay and independent finite controls, and prepared the third edition. Uriel developed and checked the arbitrary-unit classification in the previous study. For this manuscript Uriel integrated the proofs, compared the literature and verified the accompanying artifacts. A separate ChatGPT editorial rewrite supplied the short coefficient derivation and the general valuation-stratum explanation. Uriel checked the derivation and integrated it into the full manuscript. Uriel and the proof workers operated in OpenAI Codex. The editorial pass used ChatGPT. Exact model identifiers, versions and settings for these contributions were not recorded in the reproducibility materials. Independent human mathematical review remains open. The inherited local bridge is credited separately. The underlying Lean proof is Levent Alpöge's, with Claude.

\section*{Source and study archive}
\begingroup\small
The earlier studies record the field and lattice bridge, the square and companion lifts, and the arbitrary-unit classification. The source revisions and project archives below fix which statements and evidence are used here.
\begin{itemize}
\item \href{https://github.com/nousentllc/riemann-hypothesis/blob/40e56bab026552e089d7afcfeff08d2defb9c005/src/Formalism/SharpRestriction/GlobalSchurBounds/GeneralLinearActions/GenusMassVolumes.lean}{Pinned source for the global datum, completion and coordinate lattice}.
\item \href{https://github.com/nousentllc/riemann-hypothesis/blob/40e56bab026552e089d7afcfeff08d2defb9c005/src/CompanionTheory/SpectralGeometry/CountingDefinitions/AdelicEulerProducts/IsEulerProd.lean}{Pinned scalar Hermitian target and Gram disintegration}.
\item \href{https://github.com/nousentllc/riemann-hypothesis/blob/40e56bab026552e089d7afcfeff08d2defb9c005/src/CompanionTheory/SpectralGeometry/LocalGlobalProofs/AdelicAnalysis/LocalGramFiberRankOneSetFormula.lean#L310}{Original rank-one regular-target ratio theorem}.
\item \href{https://github.com/nousentllc/riemann-hypothesis/tree/63c06fe44eb700e4550e4a2b70adafe09cb1ff9b/research/uriel/experiments/ramified-gram-bridge}{Candler and Uriel, previous target-four paper and verified package}. The supporting sections on local coordinates, the original place, the finite anchor and the ratio theorem in this edition adapt that paper.
\item \href{https://github.com/leanprover/lean4/commit/819816b2e0a3bf405af45ae5c7af2491d8f5bee6}{Lean toolchain revision} and \href{https://github.com/leanprover-community/mathlib4/commit/0df444a360eaa60ab8c11dca51a86af692955474}{Mathlib revision}. The compiler and library are dependencies of the recorded kernel replay.
\item \href{https://github.com/nousentllc/riemann-hypothesis/tree/17263859a4d27c62cfc67571737355f61a080806/research/uriel/experiments/ramified-square-dilates}{First square-dilate edition, complete Lean study, replay and ZIP}.
\item \href{https://github.com/nousentllc/riemann-hypothesis/tree/459a04431bbcc912c212b64fcc298b6a07774506/research/uriel/portfolio/ramified-companion}{Companion checkpoint, written route, direct counts and checked obstruction}.
\item \href{https://github.com/nousentllc/riemann-hypothesis/tree/1747b933087347e26863fbcb3dbb82debd0441e0/research/uriel/experiments/ramified-companion-lean}{Third edition, companion endpoint and 114-module study receipt}.
\end{itemize}
\endgroup
\end{document}